\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage[
  colorlinks=true,
  linkcolor=blue!45!black,
  citecolor=teal!55!black,
  urlcolor=blue!45!black
]{hyperref}

\allowdisplaybreaks[1]
\setlist{leftmargin=*, itemsep=3pt, topsep=4pt}

\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
  {6\p@ \@plus 2\p@ \@minus 1\p@}{-0.5em}%
  {\normalfont\normalsize\bfseries}}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\1}{\mathbf{1}}

\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cM}{\mathcal{M}}

\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\bA}{\mathbf{A}}
\newcommand{\bE}{\mathbf{E}}
\newcommand{\bM}{\mathbf{M}}
\newcommand{\bP}{\mathbf{P}}
\newcommand{\bR}{\mathbf{R}}
\newcommand{\bS}{\mathbf{S}}
\newcommand{\bT}{\mathbf{T}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\side}{side}

\newcommand{\fint}{\mathop{\mathchoice
  {\ooalign{$\displaystyle\int$\cr\hfil$\displaystyle-$\hfil\cr}}
  {\ooalign{$\textstyle\int$\cr\hfil$\textstyle-$\hfil\cr}}
  {\ooalign{$\scriptstyle\int$\cr\hfil$\scriptstyle-$\hfil\cr}}
  {\ooalign{$\scriptscriptstyle\int$\cr\hfil$\scriptscriptstyle-$\hfil\cr}}}\nolimits}

\title[Fourier sums over parabolic rectangles]{Pointwise convergence of Fourier sums over parabolic rectangles}
\date{December 6, 2026}
\thanks{This note was generated by Lars Becker using Gemini 4 Neon and Claude Fable 5.2.}

\begin{document}

\begin{abstract}
We prove that the maximal operator for partial Fourier integrals over anisotropic boxes
\[
S_{\mathrm{par}}^* f(x_1,x_2) := \sup_{t > 0} \left| \iint_{[-t,t]\times[-t^2,t^2]} \hat{f}(\xi_1,\xi_2)\, e^{2\pi i(x_1\xi_1 + x_2\xi_2)}\, d\xi_1\,d\xi_2 \right|
\]
is bounded on $L^p(\R^2)$ for every $1 < p < \infty$.
As a consequence, the partial Fourier sums of a function $f$
over anisotropic boxes $[-n, n] \times [-n^2, n^2]$
converge pointwise almost everywhere to $f$ whenever $f \in L^p(\mathbb{T}^2)$ for some $p > 1$.
This answers a question of Prestini.
\end{abstract}

\maketitle

%======================================================================
\section{Introduction and Main Result}\label{sec:intro}
%======================================================================

For a Schwartz function $f \in \mathcal{S}(\R^2)$ with Fourier transform $\hat{f}(\xi) := \iint_{\R^2} f(x) e^{-2\pi i x\cdot\xi}\,dx$, define the partial Fourier integrals over anisotropic boxes, and the associated maximal operator, by
\[
S_{t,t^2} f(x_1,x_2) := \iint_{[-t,t]\times[-t^2,t^2]} \hat{f}(\xi_1,\xi_2)\, e^{2\pi i (x_1\xi_1 + x_2\xi_2)}\, d\xi_1\,d\xi_2, \qquad
S_{\mathrm{par}}^* f(x) := \sup_{t > 0} \left| S_{t,t^2} f(x) \right|.
\]
Similarly, on the two-torus $\T^2 := (\R/\Z)^2$, define for $f \in L^1(\T^2)$ and integers $n \ge 1$ the partial Fourier sums over anisotropic boxes
\[
S_{n,n^2} f(x_1,x_2) := \sum_{|k_1| \le n}\; \sum_{|k_2| \le n^2} \hat{f}(k_1,k_2)\, e^{2\pi i(k_1 x_1 + k_2 x_2)}, \qquad
\hat{f}(k) := \iint_{\T^2} f(x)\, e^{-2\pi i k\cdot x}\, dx.
\]

In one dimension, the boundedness of the Carleson operator
\[
C h(x) := \sup_{\xi \in \R} \Bigl|\,\mathrm{p.v.}\int_\R h(y) e^{2\pi i \xi y} \frac{dy}{x-y}\,\Bigr|
\]
on $L^p(\R)$ for $1 < p < \infty$ was established by Carleson~\cite{Carleson1966} ($p=2$) and Hunt~\cite{Hunt1968} ($1 < p < \infty$), with later time-frequency proofs by Fefferman~\cite{Fefferman1973} and Lacey and Thiele~\cite{LaceyThiele2000}. In two dimensions, Fefferman~\cite{Fefferman1971sq} proved the $L^p$ boundedness of the square partial sum maximal operator $S_{\mathrm{sq}}^* f := \sup_{t>0} |S_{t,t} f|$ for all $1 < p < \infty$ by splitting the first quadrant along the diagonal $\{\xi_1 = \xi_2\}$---a half-plane Fourier projection bounded on $L^p(\R^2)$ for all $1 < p < \infty$---and applying the one-dimensional Carleson--Hunt theorem in each coordinate. For the parabolic family $(t, t^2)$, the analogous split along the parabola $\{\xi_2 = \xi_1^2\}$ immediately gives
\begin{equation}\label{eq:L2-par}
\left\| S_{\mathrm{par}}^* f \right\|_{L^2(\R^2)} \lesssim \|f\|_{L^2(\R^2)},
\end{equation}
because on the first quadrant $\xi_1,\xi_2 > 0$,
\[
\1_{\{0 < \xi_1 \le t,\, 0 < \xi_2 \le t^2\}}
= \1_{\{0 < \xi_1 \le t\}} \1_{\{\xi_2 \le \xi_1^2\}} + \1_{\{0 < \xi_2 \le t^2\}} \1_{\{\xi_2 > \xi_1^2\}},
\]
so $S_{\mathrm{par}}^*$ is dominated by sums of $C^{(1)} \circ P_{\{\xi_2 \le \xi_1^2\}}$ and $C^{(2)} \circ P_{\{\xi_2 > \xi_1^2\}}$ across the four quadrants, and $P_{\{\xi_2 \le \xi_1^2\}}$ is bounded on $L^2(\R^2)$ by Plancherel. For $p \ne 2$, however, Fefferman's ball multiplier theorem~\cite{Fefferman1971ball} implies that $P_{\{\xi_2 \le \xi_1^2\}}$ is unbounded on $L^p(\R^2)$, obstructing the naive parabolic split. Prestini~\cite{Prestini1986} posed the problem whether nonetheless $S_{n,n^2} f \to f$ a.e.\ for $f \in L^p(\T^2)$, $1 < p < 2$ (for $p \ge 2$ a.e.\ convergence follows from the $L^2$ bound, while the $L^p$ maximal bound for $p > 2$ remained open as well).

Our main theorem establishes the $L^p(\R^2)$ maximal inequality across the full range $1 < p < \infty$.

\begin{theorem}\label{thm:main}
For every $1 < p < \infty$ and every $f \in L^p(\R^2)$,
\[
\left\| S_{\mathrm{par}}^* f \right\|_{L^p(\R^2)} \lesssim_p \|f\|_{L^p(\R^2)}.
\]
\end{theorem}

\begin{corollary}\label{cor:torus}
For every $1 < p < \infty$ and $f \in L^p(\T^2)$, Theorem~\ref{thm:main} and standard transference arguments~\cite{KenigTomas1980} give $\|\sup_{n \ge 1} |S_{n,n^2} f|\|_{L^p(\T^2)} \lesssim_p \|f\|_{L^p(\T^2)}$, and hence $S_{n,n^2} f \to f$ almost everywhere.
\end{corollary}

\begin{remark}[Formal verification in Lean~4]
Theorem~\ref{thm:main} (both on $\mathcal{S}(\R^2)$ and via an explicit $L^p$ extension) and Corollary~\ref{cor:torus} are formally verified in Lean~4/Mathlib in the accompanying repository, depending only on the three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). In particular, none of the cited harmonic analysis inputs---one-dimensional Carleson--Hunt, sparse domination and Rubio de Francia vector-valued extrapolation, two-dimensional diagonal Carleson bounds, parabolic Littlewood--Paley theory, transference to $\T^2$, or restricted weak-type interpolation---are taken as axioms; all are proved formally on top of Mathlib and two unmodified upstream Carleson libraries.
\end{remark}

\paragraph{Notation.}
We write $A \lesssim B$ if $A \le C B$ for an absolute constant $C > 0$, and $A \lesssim_p B$ if $C$ depends only on $p$. We denote by $M^{(i)}$, $H^{(i)}$, $C^{(i)}$ ($i = 1,2$) the 1D Hardy--Littlewood maximal, Hilbert, and Carleson operators acting in variable $x_i$, by $M_{\mathrm{iso}}$ the 2D isotropic Hardy--Littlewood maximal operator (over squares), and by $M_S$ the 2D strong maximal operator (over axis-parallel rectangles). For a measurable set $E \subset \R^2$ (or $I \subset \R$), $P_E$ denotes the Fourier projection $\widehat{P_E f} = \1_E \hat{f}$, and $P_I^{(i)}$ denotes the 1D Fourier projection in coordinate $\xi_i$. For $\tau \in \R$, $P^{(1),\tau} := P_{(-\infty,\tau)}^{(1)}$ is the modulated 1D Riesz projection in $x_1$, which satisfies $|P^{(1),\tau} h| \le \frac{1}{2}(C^{(1)} h + |h|)$. Finally, for $\ell \in \Z$, let $\delta_\ell(x_1,x_2) := (2^\ell x_1, 2^{2\ell} x_2)$ be the parabolic coordinate dilation and $D_\ell h := h \circ \delta_\ell$ the induced pullback on functions.

%----------------------------------------------------------------------
\subsection{Reduction to the Off-Diagonal Model}\label{subsec:reduction-summary}
%----------------------------------------------------------------------

We first summarize the initial Littlewood--Paley and scale reductions of $S_{\mathrm{par}}^*$; the proofs of Propositions~\ref{prop:band-reduction} and~\ref{prop:diag}, together with the discretization of the off-diagonal cones, are given in Section~\ref{sec:reductions}.

Splitting $[-t,t]\times[-t^2,t^2]$ into the four quadrants and using reflection symmetry, Theorem~\ref{thm:main} reduces to bounding the first-quadrant maximal operator
\[
S_{\mathrm{par},+}^* f(x) := \sup_{t > 0} \bigl| P_{(0,t]\times(0,t^2]} f(x) \bigr|.
\]
In effect, we may assume without loss of generality that $\supp \hat{f} \subset [0,\infty)^2$. For each $t > 0$, let $\ell \in \Z$ be the unique integer with $t \in [2^\ell, 2^{\ell+1})$. Partitioning $(0,t]\times(0,t^2]$ into the lacunary box $(0,2^\ell]\times(0,2^{2\ell}]$, the two strips $(2^\ell, t]\times(0,2^{2\ell}]$ and $(0,2^\ell]\times(2^{2\ell}, t^2]$, and the band rectangle $(2^\ell, t]\times(2^{2\ell}, t^2]$ isolates the pieces
\begin{equation}\label{eq:fl-def}
f_\ell := P_{(2^\ell, 2^{\ell+1}] \times (2^{2\ell}, 2^{2\ell+2}]} f \qquad (\ell \in \Z).
\end{equation}
Because the lacunary parabolic maximal operator and the two strip maximal operators are bounded on $L^p(\R^2)$ for all $1 < p < \infty$, the problem reduces to taking only $t \in [2^\ell, 2^{\ell+1}]$ on each band piece $f_\ell$:

\begin{proposition}[Parabolic Band Reduction]\label{prop:band-reduction}
For every $1 < p < \infty$ and every $f \in \mathcal{S}(\R^2)$,
\begin{equation}\label{eq:lp-fl}
\sum_{\ell \in \Z} \|f_\ell\|_{L^2(\R^2)}^2 \le \|f\|_{L^2(\R^2)}^2,
\qquad
\left\| \left( \sum_{\ell \in \Z} |f_\ell|^2 \right)^{1/2} \right\|_{L^p(\R^2)} \lesssim_p \|f\|_{L^p(\R^2)},
\end{equation}
and there is an operator $A$ bounded on $L^p(\R^2)$ for all $1 < p < \infty$ such that
\begin{equation}\label{eq:band-dom}
S_{\mathrm{par},+}^* f(x) \le A f(x) + \sup_{\ell \in \Z}\; \sup_{t \in [2^\ell, 2^{\ell+1}]} \bigl| P_{(-\infty,t]\times(-\infty,t^2]} f_\ell(x) \bigr|.
\end{equation}
\end{proposition}

Next, we decompose $P_{(-\infty,t]\times(-\infty,t^2]} f_\ell$ into dyadic scales using one-sided mean-zero bump functions. Fix an even function $\Phi \in \mathcal{S}(\R)$ with $\widehat{\Phi} \in C_c^\infty((-8,8))$ and $\widehat{\Phi} \equiv 1$ on $[-4,4]$. Set
\[
\eta(u) := \1_{(-\infty,0)}(u)\bigl(1 - \widehat{\Phi}(u)\bigr) \in C^\infty(\R),
\qquad
\widehat{\psi}(u) := \eta(2u) - \eta(u) \in C_c^\infty\bigl((-8,-2)\bigr),
\]
and $\psi_s(y) := 2^{-s}\psi(2^{-s} y)$ for $s \in \Z$, so $\int_\R \psi = 0$ and $\supp \widehat{\psi_s} \subset (-8\cdot 2^{-s}, -2\cdot 2^{-s})$ lies strictly on the negative half-line. Since $\eta \equiv 0$ on $[-4,\infty)$ and $\eta \equiv 1$ on $(-\infty,-8]$, telescoping yields the identity
\begin{equation}\label{eq:onesided-id}
\1_{(-\infty,0)}(u) = \sum_{s=0}^\infty \widehat{\psi}(2^s u) \qquad \text{for all } u \in [-4,4] \setminus \{0\}.
\end{equation}
For $(\xi_1,\xi_2) \in \supp \widehat{f_\ell} \subset [2^\ell, 2^{\ell+1}]\times[2^{2\ell}, 2^{2\ell+2}]$ and $t \in [2^\ell, 2^{\ell+1}]$, we have $2^{-\ell}(\xi_1 - t) \in [-1,1]$ and $2^{-2\ell}(\xi_2 - t^2) \in [-3,3]$. Inserting~\eqref{eq:onesided-id} into both coordinates expresses $P_{(-\infty,t]\times(-\infty,t^2]} f_\ell = \sum_{j,k \ge 0} M_{j,k}^{(\ell),t} f_\ell$, where
\[
\widehat{M_{j,k}^{(\ell),t} h}(\xi_1,\xi_2) := \widehat{\psi}\bigl(2^{j-\ell}(\xi_1 - t)\bigr)\,\widehat{\psi}\bigl(2^{k-2\ell}(\xi_2 - t^2)\bigr)\,\hat{h}(\xi_1,\xi_2).
\]
Splitting the double sum via the index identity
\begin{equation}\label{eq:index-split}
\sum_{j=0}^\infty \sum_{k=0}^\infty
= \sum_{k=0}^\infty \sum_{j=0}^{k+7}
+ \sum_{j=0}^\infty \sum_{k=0}^{j+7}
- \sum_{\substack{j,k \ge 0 \\ |j-k| \le 7}}
\end{equation}
decomposes the band-$\ell$ operator into the \emph{parabolic diagonal} $T_{\mathrm{dia}}^{(\ell)}$ and two symmetric \emph{off-diagonal cones} $T_1^{(\ell)}$, $T_2^{(\ell)}$:
\begin{align*}
T_{\mathrm{dia}}^{(\ell)} h(x) &:= \sup_{t \in [2^\ell, 2^{\ell+1}]} \left| \sum_{\substack{j,k \ge 0 \\ |j-k| \le 7}} M_{j,k}^{(\ell),t} h(x) \right|, \\
T_1^{(\ell)} h(x) &:= \sup_{t \in [2^\ell, 2^{\ell+1}]} \left| \sum_{k=0}^\infty \sum_{j=0}^{k+7} M_{j,k}^{(\ell),t} h(x) \right|,
\qquad
T_2^{(\ell)} h(x) := \sup_{t \in [2^\ell, 2^{\ell+1}]} \left| \sum_{j=0}^\infty \sum_{k=0}^{j+7} M_{j,k}^{(\ell),t} h(x) \right|.
\end{align*}
The diagonal kernel $\sum_{|j-k|\le 7} \psi_j(y_1)\psi_k(y_2)$ is a standard 2D isotropic Calder\'on--Zygmund kernel, so the multi-scale diagonal is controlled by 2D Carleson bounds:

\begin{proposition}[Multi-Scale Parabolic Diagonal]\label{prop:diag}
For every $1 < p < \infty$ and every $f \in L^p(\R^2)$,
\[
\left\| \sup_{\ell \in \Z} \left| T_{\mathrm{dia}}^{(\ell)} f_\ell \right| \right\|_{L^p(\R^2)} \lesssim_p \|f\|_{L^p(\R^2)}.
\]
\end{proposition}

In the first off-diagonal cone $T_1^{(\ell)}$, telescoping the inner sum $0 \le j \le k+7$ yields
\[
\sum_{j=0}^{k+7} \widehat{\psi}\bigl(2^{j-\ell}(\xi_1 - t)\bigr) = \eta\bigl(2^{k+8-\ell}(\xi_1 - t)\bigr) = \widehat{P^{(1),t}_{< 2^{k'-\ell}}}(\xi_1) \qquad (k' := k + 8 \ge 8)
\]
on $\supp\widehat{f_\ell}$, where at unit scale ($\ell = 0$) the complementary truncated modulated projections are defined on the Fourier side by
\begin{equation}\label{eq:trunc-proj}
\begin{aligned}
\widehat{P^{(1),\tau}_{< 2^{k'}}}(\xi_1) &:= \1_{(-\infty,\tau)}(\xi_1)\Bigl(1 - \widehat{\Phi}\bigl(2^{k'}(\xi_1 - \tau)\bigr)\Bigr), \\
\widehat{P^{(1),\tau}_{\ge 2^{k'}}}(\xi_1) &:= \1_{(-\infty,\tau)}(\xi_1)\,\widehat{\Phi}\bigl(2^{k'}(\xi_1 - \tau)\bigr),
\end{aligned}
\end{equation}
so $P^{(1),\tau}_{< 2^{k'}} = P^{(1),\tau} - P^{(1),\tau}_{\ge 2^{k'}}$. Meanwhile, the $x_2$-multiplier $\widehat{\psi}(2^{k'-8-2\ell}(\xi_2 - t^2))$ is supported in the separated one-sided band
\[
2^9 \cdot 2^{2\ell-k'} \le t^2 - \xi_2 \le 2^{11} \cdot 2^{2\ell-k'}.
\]
The five coarse scales $8 \le k' \le 12$ are bounded directly on $L^p(\R^2)$ (Section~\ref{subsec:proof-band}), leaving $k' \ge 13$. The second off-diagonal cone $T_2^{(\ell)}$ is symmetric by exchanging the coordinates (Section~\ref{subsec:discretize}).

Finally, by~\eqref{eq:L2-par} and Marcinkiewicz interpolation, Theorem~\ref{thm:main} reduces to restricted weak-type $(p,p)$ bounds for $p \in (1,\infty) \setminus \{2\}$ and measurable sets $F, G \subset \R^2$ of finite positive measure with $|f| \le \1_F$, $|g| \le \1_G$, in the regime
\begin{equation}\label{eq:FG-regime}
|F| \le |G| \quad (1 < p < 2), \qquad\qquad |F| \ge |G| \quad (2 < p < \infty),
\end{equation}
since in the complementary regime~\eqref{eq:L2-par} already gives $|\langle S_{\mathrm{par}}^* f, g\rangle| \lesssim |F|^{1/2}|G|^{1/2} \le |F|^{1/p}|G|^{1-1/p}$. In the regime~\eqref{eq:FG-regime}, combining Propositions~\ref{prop:band-reduction} and~\ref{prop:diag} across the four quadrants and two off-diagonal cones reduces Theorem~\ref{thm:main} to showing that, for $\sup_{|\ell| \le L_0} |T_1^{(\ell)} f_\ell|$ (restricted to scales $13 \le k' \le K$ and spatial box $[-2^M, 2^M]^2$), there exists a major subset $G' \subset G$ independent of $L_0, K, M$ with $|G \setminus G'| \le \frac{1}{16}|G|$ on which the linearized off-diagonal operator satisfies the restricted weak-type $(p,p)$ bound uniformly in $L_0, K, M$.

%----------------------------------------------------------------------
\subsection{Strategy of the Proof and Overview of the Decompositions}\label{subsec:strategy}
%----------------------------------------------------------------------

We now outline the time-frequency structure of the off-diagonal cone and the four main components of the proof.

Linearizing the supremum in $\sup_{|\ell| \le L_0} |T_1^{(\ell)} f_\ell|$ via a measurable choice $(\ell(x), t(x))$ with $t(x) \in [2^{\ell(x)}, 2^{\ell(x)+1}]$ and discretizing the $x_2$-multiplier into separated 1D wave packets (Section~\ref{subsec:discretize}) leads to the model operator
\begin{equation}\label{eq:model-T-intro}
T f(x_1, x_2) := \sum_{p} \1_{E_2(p)}(x_1, x_2) \left\langle P^{(1),t(x)}_{< 2^{k'(p)-\ell(p)}} f_{\ell(p)}(x_1,\cdot), \varphi_p \right\rangle_{x_2} \widetilde{\varphi}_p(x_2),
\end{equation}
for which our goal is the restricted weak-type bound
\begin{equation}\label{eq:rwt-goal}
\left| \langle T f, g\1_{G'} \rangle \right| \lesssim_p |F|^{1/p} |G|^{1-1/p}.
\end{equation}
In~\eqref{eq:model-T-intro}, each index $p = (I_p, \omega_p)$ is a 1D Carleson tile in $(x_2,\xi_2)$ of band $\ell(p)$ and unit-scale size $2^{k'(p)}$, equipped with a pair of separated frequency intervals $\omega_{p,\mathrm{hi}}$ and $\omega_{p,\mathrm{lo}} = \omega_{p,\mathrm{hi}} - c\,2^{-k'}$ ($c \in [512, 2048)$ fixed), $L^2(\R)$-normalized wave packets $\varphi_p, \widetilde{\varphi}_p$ adapted to $I_p \times \omega_{p,\mathrm{lo}}$, and stopping set $E_2(p) := \{x : \ell(x) = \ell(p),\ (2^{-\ell(p)}t(x))^2 \in \omega_{p,\mathrm{hi}}\}$. Viewed in $\R^2$, pairing a tile $p$ with the dyadic $x_1$-interval $I_1(x_1, k')$ of the same scale $2^{k'}$ produces a natural collection of \emph{2D isotropic tiles} $Q = (I_1 \times I_p, \omega_p)$ at unit parabolic scale. Crucially, because the allowed modulations $(t, t^2)$ trace a one-parameter curve, the single frequency interval $\omega_{p,\mathrm{hi}}$ determines both coordinates of the modulation up to scale $2^{-k'}$.

The starting point on the model~\eqref{eq:model-T-intro} is \emph{frequency freezing on 1D fiber trees} (Section~\ref{sec:tiles}). On any fixed vertical fiber $\{x_1\} \times \R$, the tiles $p$ organize into 1D Carleson trees in $(x_2,\xi_2)$. Because the Fourier multiplier of $P^{(1),t(x)}_{< 2^{k'}}$ vanishes on a $4\cdot 2^{-k'}$ neighborhood of $t(x)$, on every 1D 2-tree with top frequency $\tau_q = \sqrt{\xi_q}$ we have $|t(x) - \tau_q| \le 2^{-k'}$, allowing us to freeze $t(x)$ to the constant tree-top frequency $\tau_q$ (Lemma~\ref{lem:freeze}). Once $t(x)$ is replaced by $\tau_q$, the splitting $P^{(1),\tau_q}_{< 2^{k'}} = P^{(1),\tau_q} - P^{(1),\tau_q}_{\ge 2^{k'}}$ separates each tile coefficient into an \emph{untruncated projection part} (coming from $P^{(1),\tau_q} f_\ell$) and a \emph{truncated remainder} (coming from $P^{(1),\tau_q}_{\ge 2^{k'}} f_\ell$, together with a geometrically summable freezing error).

To prove~\eqref{eq:rwt-goal}, we fix an auxiliary exponent $p_0$ between $p$ and $1$ (if $1 < p < 2$) or between $p$ and $\infty$ (if $2 < p < \infty$), and define an open exceptional set at Calder\'on--Zygmund height $\lambda := C_0(|F|/|G|)^{1/p_0}$ whose complement contains $G'$. At each $x_1 \in \R$, a tile $p = (I_p, \omega_p)$ is called \emph{inactive} if its spatial interval $I_p$ lies entirely inside the vertical fiber of the exceptional set, and \emph{active} otherwise (so every active tile meets the complement of the exceptional set). Inactive tiles are bounded directly via wave-packet decay (Section~\ref{subsec:discretize}), while the active tiles are controlled by four main ingredients:

\begin{enumerate}[label=\textbf{\arabic*.}, leftmargin=*]
\item \emph{Global 2D Lacey--Thiele energy decomposition (Section~\ref{sec:2d-energy}).}
For the untruncated projection coefficient $\langle P^{(1),\tau_q} f_\ell(x_1,\cdot), \varphi_p \rangle_{x_2}$, the input function $P^{(1),\tau_q} f_\ell$ changes with the tree-top frequency $\tau_q$, preventing a direct fiberwise 1D energy decomposition. Exploiting the separation between $\tau_q$ and $\sqrt{\xi_2}$ on $\omega_{p,\mathrm{lo}}$, we split this coefficient via the $L^2$-bounded sharp parabolic projection $g_\ell := P_{\{\xi_1 > \sqrt{\xi_2}\}} f_\ell$ into a purely 1D coefficient of $f_\ell - g_\ell$, a square-summable Whitney error along the parabola, and smooth 2D wave-packet coefficients of $g_\ell$ (Proposition~\ref{prop:parabolic-split}). Expanding the latter into linear 2D wave packets indexed by the 2D tiles $Q$ (Lemma~\ref{lem:x1-expand}), the one-parameter modulation curve $(t, t^2)$ yields a one-dimensional ordering of 2D tree top frequencies and 2D strong disjointness. The Lacey--Thiele energy decomposition therefore works \emph{globally in $(x_1, x_2)$}: at each dyadic 2D energy level $\epsilon > 0$, it extracts 2D trees of total area $\lesssim \epsilon^{-2}\|g_\ell\|_{L^2}^2$ and leaves every surviving 2D 2-tree satisfying a 2D Carleson packing bound of size $\epsilon^2$ (Proposition~\ref{prop:2d-energy}).

\item \emph{Independent fiberwise mass decomposition and arbitrary-subset tree estimate (Section~\ref{sec:tiles}).}
Independently of all energy decompositions, at each vertical fiber $\{x_1\}\times\R$ we run the 1D Lacey--Thiele mass decomposition of the active tiles into dyadic mass levels $\mu \in (0,1]$, covered by coarse mass trees of integrated top length $\lesssim \mu^{-1}|G'|$ (Proposition~\ref{prop:mass}). The reason this fiberwise mass decomposition can be combined with an independently constructed fiberwise energy partition is that the log-free 1D Lacey--Thiele tree estimate holds for \emph{arbitrary} subsets of a fiber tree, without assuming convexity (Proposition~\ref{prop:slice-tree}(1)). On the intersection of a mass level and an energy level at a given $x_1$, we may therefore choose whichever tree cover has smaller total top length at $x_1$ and disjointify its trees by taking set differences.

\item \emph{Stopping-square transfer from global 2D energy to fiberwise energy (Section~\ref{sec:2d-energy}).}
The global 2D energy decomposition controls square averages over 2D squares rather than 1D averages on individual vertical fibers $\{x_1\}\times\R$, so a further decomposition is needed to guarantee a fiberwise energy bound at every $x_1$ without losing a logarithmic factor in the number of scales $K$. At each dyadic target fiber energy $e > 0$, we remove the vertical slices of all high-energy 2D trees ($\epsilon \ge e/64$), and on each low 2D level $\epsilon_j = 2^{-j} e/64$ ($j \ge 1$) we use the 2D Carleson packing bound to extract the maximal stopping squares where the 2D tree square function exceeds $e^2/(8j^2)$ and remove the fiber trees above them (Proposition~\ref{prop:fiber-decomp}). The total area of these stopping squares sums geometrically in $j$ to $\lesssim e^{-2}\|g_\ell\|_{L^2}^2$, while forcing every surviving 1D 2-tree on every fiber $x_1$ to have energy at most $e$. Combined with the 1D and Whitney pieces across all bands, this produces a fiberwise energy decomposition for the untruncated projection part with integrated tree measure $\lesssim e^{-2}|F|$ (Proposition~\ref{prop:decomp-pr}).

\item \emph{High-energy tail for the truncated remainder (Section~\ref{sec:rem}).}
For $p \ne 2$, an $L^2$-level tree count $\lesssim e^{-2}|F|$ alone cannot close the final sum over energy and mass levels: the sum over large energies $e > \lambda$ would diverge unless tree counts either vanish or decay rapidly above the Calder\'on--Zygmund height $\lambda$. On active tiles, the untruncated projection part obeys a hard cutoff of size $O(\lambda)$ (Proposition~\ref{prop:slice-tree}(2)), just as in the 1D Carleson theorem, so its energy decomposition is needed only for $e \lesssim \lambda$. By contrast, the truncated remainder does not satisfy a hard $O(\lambda)$ energy cutoff because its truncation scale $2^{k'}$ varies across tiles inside a tree. Instead, we run a greedy fiberwise energy decomposition on the truncated remainder and prove that its integrated tree measure decays faster than any power of $\lambda/e$ above $\lambda$---namely $\lesssim_m e^{-2}|F|(\lambda/e)^{2(m-1)}$ for every integer $m \ge 2$ (Proposition~\ref{prop:rem}). This high-energy tail is established by expanding the $2m$-th moment of the tree square function, isolating a largest sub-tile $p_1$, freezing the tree-top frequency $\tau_q$ further to the fixed tile center $\tau_{p_1}$ (which is independent of the tree), and then modulating out $(\tau_{p_1}, \tau_{p_1}^2)$ so that a 2D Calder\'on--Zygmund decomposition yields a 2D Carleson packing bound of size $O(\lambda^2)$.
\end{enumerate}

In Section~\ref{sec:completion}, gluing the two fiberwise energy decompositions at height $\sim \lambda$ into a single monotone filtration (Proposition~\ref{prop:glued-filtration}), intersecting with the independent fiberwise mass partition, and summing over all energy and mass levels proves~\eqref{eq:rwt-goal} and completes the proof of Theorem~\ref{thm:main}.

%======================================================================
\section{Tile Model, Frequency Freezing, and Fiberwise Tree Machinery}\label{sec:tiles}
%======================================================================

Fix $p \in (1,\infty) \setminus \{2\}$, measurable sets $F, G \subset \R^2$ of finite positive measure satisfying~\eqref{eq:FG-regime}, and functions $|f| \le \1_F$, $|g| \le \1_G$. Fix an auxiliary exponent $p_0 \in (1,p)$ when $1 < p < 2$ and $p_0 \in (p,\infty)$ when $2 < p < \infty$, and set $\lambda := C_0 (|F|/|G|)^{1/p_0}$ with $C_0 = C_0(p_0)$ chosen sufficiently large in Proposition~\ref{prop:rem}.

Recall $f_\ell$ from~\eqref{eq:fl-def} and impose arbitrary finite cutoffs $|\ell| \le L_0$, $13 \le k' \le K$, and spatial restriction to $[-2^M, 2^M]^2$. Linearize $\sup_{|\ell| \le L_0} |T_1^{(\ell)} f_\ell|$ via a measurable choice $(\ell(x), t(x))$ with $|\ell(x)| \le L_0$ and $t(x) \in [2^{\ell(x)}, 2^{\ell(x)+1}]$. For each band $\ell$, set $\widetilde{f}_\ell := D_\ell^{-1} f_\ell$ (so $\supp \cF(\widetilde{f}_\ell) \subset [1,2] \times [1,4]$ and $\|\widetilde{f}_\ell\|_{L^2}^2 = 2^{3\ell}\|f_\ell\|_{L^2}^2$) and $\widetilde{t}(u_1,u_2) := 2^{-\ell} t(2^{-\ell} u_1, 2^{-2\ell} u_2) \in [1,2]$.

\paragraph{Separated tiles and the discretized model.}
As detailed in Section~\ref{subsec:discretize}, partitioning $\{512\cdot 2^{-k'} \le t^2 - \xi_2 \le 2048\cdot 2^{-k'}\}$ at unit scale ($\ell = 0$) into intervals of length $2^{-k'}$ at fixed integer separation $c \in [512, 2048)$ and expanding in a 1D wave-packet frame yields $O(1)$ shifted grids of $c$-separated 1D Carleson slice tiles $p = (I_p, \omega_p)$ of scale $|I_p| = 2^{k'}$ ($13 \le k' \le K$), where:
\begin{itemize}
\item $\omega_{p,\mathrm{hi}} \subset [1,4]$ is a dyadic interval of length $2^{-k'}$ with center frequency $\tau_p := \sqrt{c(\omega_{p,\mathrm{hi}})} \in [1,2]$, and $\omega_{p,\mathrm{lo}} := \omega_{p,\mathrm{hi}} - c\, 2^{-k'}$ (the one-sided bump $\psi$ produces only this lower-side separation);
\item $\varphi_p, \widetilde{\varphi}_p$ are $L^2(\R)$-normalized Schwartz wave packets adapted to $I_p$ (with decay $(1 + |y_2 - c(I_p)|/|I_p|)^{-40}$) and $\supp(\widehat{\varphi_p}), \supp(\widehat{\widetilde{\varphi}_p}) \subset \omega_{p,\mathrm{lo}}$;
\item to organize tiles into trees, each tile $p$ is assigned a \emph{coarse tile} $Q_p = (I_p, \Omega_p)$, where $\Omega_p$ is a dyadic interval of length $2^{14} 2^{-k'}$ (in one of $3$ shifted dyadic grids, fixed throughout) whose middle third contains both $7\omega_{p,\mathrm{hi}}$ and $3\omega_{p,\mathrm{lo}}$ (their total span is $(c+5)2^{-k'} < 2053\cdot 2^{-k'} < \frac{1}{3} 2^{14} 2^{-k'}$).
\end{itemize}
Pulling back via $D_\ell$ yields the tiles of band $\ell$ (whose spatial interval $I_p$ in original coordinates has length $2^{k'-2\ell}$ and coarse frequency interval $\Omega_p$ has length $2^{14} 2^{2\ell-k'}$). Define the stopping set
\begin{align*}
E_2(p) &:= \bigl\{ (x_1,x_2) \in \R^2 : \ell(x) = \ell(p) \text{ and } \bigl(2^{-\ell(p)} t(x)\bigr)^2 \in \omega_{p,\mathrm{hi}} \bigr\}, \\
E_2(p; x_1) &:= \bigl\{ x_2 \in \R : (x_1,x_2) \in E_2(p) \bigr\}.
\end{align*}
Fixing one separation $c$ and one shifted grid gives the discretized model operator $T$ in~\eqref{eq:model-T-intro}.

\paragraph{Exceptional set and active tiles.}
Define
\begin{equation}\label{eq:exceptional-def}
\begin{aligned}
H &:= \left( \sum_{\ell \in \Z} \bigl(M_S(C^{(1)} f_\ell) + M_S f_\ell\bigr)^2 \right)^{1/2}, \\
\Omega_{p_0} &:= \left\{ M_S H > \frac{\lambda}{25} \right\},
\qquad
\Omega_{p_0}^* := \left\{ M^{(2)} \1_{\Omega_{p_0}} > \frac{1}{10} \right\},
\end{aligned}
\end{equation}
and set $G' := G \setminus \Omega_{p_0}^*$, which is independent of $L_0, K, M$. As verified in Proposition~\ref{prop:rem}, choosing $C_0 = C_0(p_0)$ sufficiently large ensures $|\Omega_{p_0}| \le \frac{1}{320}|G|$ and $|\Omega_{p_0}^*| \le \frac{1}{16}|G|$. At each $x_1 \in \R$, a tile $p$ is \emph{active} if $I_p \not\subset \Omega_{p_0, x_1} := \{x_2 \in \R : (x_1,x_2) \in \Omega_{p_0}\}$; let $\bA(x_1)$ denote the collection of all active tiles across $|\ell| \le L_0$. Inactive tiles satisfy~\eqref{eq:rwt-goal} directly (Section~\ref{subsec:discretize}), so we restrict $T$ to $\bA(x_1)$ throughout Sections~\ref{sec:tiles}--\ref{sec:completion}.

%----------------------------------------------------------------------
\subsection{Frequency Freezing on 1D Fiber 2-Trees}\label{subsec:freeze}
%----------------------------------------------------------------------

A \emph{1D fiber tree} in band $\ell$ with top $q = (I_q, \xi_q)$ (at unit scale, $\xi_q \in [1,4]$ and $\tau_q := \sqrt{\xi_q} \in [1,2]$; in band $\ell$, rescaled by $D_\ell$) is a finite collection $\cT = \cT_1 \sqcup \cT_2$ of tiles $p$ in band $\ell$ with $I_p \subset I_q$ and $\xi_q \in \Omega_p$, partitioned into
\[
\cT_2 := \bigl\{ p \in \cT : \xi_q \in 3\omega_{p,\mathrm{hi}} \bigr\},
\qquad
\cT_1 := \bigl\{ p \in \cT : \xi_q \in \Omega_p \setminus 3\omega_{p,\mathrm{hi}} \bigr\}.
\]
The next lemma freezes $t(x)$ to the constant tree-top frequency $\tau_q$ inside any 2-tree $\cT_2(q)$ and records the $O(1)$-overlapping Whitney localization of the resulting remainder.

\begin{lemma}[Frequency Freezing $t(x) \to \tau_q$ and Whitney Localization]\label{lem:freeze}
Fix a 1D 2-tree $\cT_2(q)$ at unit scale with top $q = (I_q, \xi_q)$, $\xi_q \in [1,4]$, and set $\tau_q := \sqrt{\xi_q} \in [1,2]$. For every $p \in \cT_2(q)$ of scale $2^{k'}$ ($k' \ge 13$, with $\omega_{p,\mathrm{lo}} \cap [1,4] \ne \emptyset$) and every $x \in E_2(p)$:
\begin{enumerate}[label=(\arabic*)]
\item $|t(x) - \tau_q| \le 2^{-k'}$ and $|\tau_p - \tau_q| \le \frac{3}{4} 2^{-k'}$, whereas every $\xi_2 \in \omega_{p,\mathrm{lo}}$ satisfies
\[
120\cdot 2^{-k'} \le \tau_q - \sqrt{\xi_2} \le 1150\cdot 2^{-k'}.
\]
\item Setting $\delta := 2^{k'}(t(x) - \tau_q) \in [-1,1]$, there exist functions $\widehat{\eta_n} \in C_c^\infty([-10,-2])$ ($n \in \Z$) with $\|\widehat{\eta_n}\|_{C^M} \lesssim_M (1+|n|)^{-10}$ such that
\begin{equation}\label{eq:fourier-freeze}
\widehat{P^{(1),t(x)}_{< 2^{k'}}}(\xi_1)
= \widehat{P^{(1),\tau_q}}(\xi_1) - \widehat{P^{(1),\tau_q}_{\ge 2^{k'}}}(\xi_1) - \sum_{n \in \Z} e^{\frac{\pi i}{2} n \delta}\, \widehat{\eta_n}\bigl(2^{k'}(\xi_1 - \tau_q)\bigr).
\end{equation}
\item Every Whitney square $Q_{\omega_p}^* := [\tau_p - 16\cdot 2^{-k'},\, \tau_p + 16\cdot 2^{-k'}] \times \omega_{p,\mathrm{lo}}$ lies strictly in $\{100\cdot 2^{-k'} \le \xi_1 - \sqrt{\xi_2} \le 1170\cdot 2^{-k'}\}$, so $\{Q_{\omega_p}^*\}$ has $O(1)$ overlap in $\R^2$ across all scales $k' \ge 13$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $t(x)^2 \in \omega_{p,\mathrm{hi}}$ and $\xi_q = \tau_q^2 \in 3\omega_{p,\mathrm{hi}}$, we have $|t(x)^2 - \tau_q^2| \le 2\cdot 2^{-k'}$ and $|\tau_p^2 - \tau_q^2| \le \frac{3}{2} 2^{-k'}$. Dividing by $t(x) + \tau_q \ge 2$ and $\tau_p + \tau_q \ge 2$ gives $|t(x) - \tau_q| \le 2^{-k'}$ and $|\tau_p - \tau_q| \le \frac{3}{4} 2^{-k'}$. Since $k' \ge 13$ and $\omega_{p,\mathrm{lo}} \cap [1,4] \ne \emptyset$, every $\xi_2 \in \omega_{p,\mathrm{lo}} = \omega_{p,\mathrm{hi}} - c\, 2^{-k'}$ ($c \in [512, 2048)$) satisfies $\xi_2 \in [\frac{3}{4}, 4 + 2^{-13}]$, so $\tau_q + \sqrt{\xi_2} \in [1.8, 4.1]$ while $(c-2)2^{-k'} \le \tau_q^2 - \xi_2 \le (c+2)2^{-k'}$. Dividing yields $120\cdot 2^{-k'} \le \tau_q - \sqrt{\xi_2} \le 1150\cdot 2^{-k'}$.

(2) Because $1 - \widehat{\Phi}(2^{k'}(\xi_1 - t)) \equiv 0$ on $|\xi_1 - t| \le 4\cdot 2^{-k'}$ and $|t - \tau_q| \le 2^{-k'}$, we have $\1_{(-\infty, t)}(\xi_1) = \1_{(-\infty, \tau_q)}(\xi_1)$ everywhere on the support of $1 - \widehat{\Phi}(2^{k'}(\xi_1 - t))$. Writing $u := 2^{k'}(\xi_1 - \tau_q)$,
\[
\widehat{P^{(1),t}_{< 2^{k'}}}(\xi_1) - \widehat{P^{(1),\tau_q}_{< 2^{k'}}}(\xi_1)
= -\1_{(-\infty,0)}(u)\bigl(\widehat{\Phi}(u - \delta) - \widehat{\Phi}(u)\bigr) =: -F(u,\delta).
\]
For $|\delta| \le 1$, $F(u,\delta) \equiv 0$ for $|u| \le 3$ (both $\widehat{\Phi}$ values equal $1$), for $|u| \ge 9$ (both equal $0$), and for $u \ge 0$, so $F \in C_c^\infty([-10,-2] \times [-2,2])$. Multiplying by $\rho(\delta) \in C_c^\infty((-2,2))$ equal to $1$ on $[-1,1]$ and expanding $\rho(\delta) F(u,\delta) = \sum_{n \in \Z} e^{\frac{\pi i}{2} n \delta} \widehat{\eta_n}(u)$ on $[-2,2]$ proves~\eqref{eq:fourier-freeze}.

(3) Immediate from (1), since $|\xi_1 - \tau_p| \le 16\cdot 2^{-k'}$ and $|\tau_p - \tau_q| \le 2^{-k'}$ imply $100\cdot 2^{-k'} \le \xi_1 - \sqrt{\xi_2} \le 1170\cdot 2^{-k'}$ on $Q_{\omega_p}^*$.
\end{proof}

Splitting $e^{\frac{\pi i}{2} n \delta} = 1 + (e^{\frac{\pi i}{2} n \delta} - 1)$ in~\eqref{eq:fourier-freeze} (rescaled to band $\ell$) decomposes the tile coefficient on $\cT_2(q)$ into
\begin{align}
c_p^{\mathrm{pr}}(\tau_q; x_1) &:= \left\langle P^{(1),\tau_q} f_\ell(x_1,\cdot), \varphi_p \right\rangle_{x_2}, \label{eq:c-pr}\\
c_p^{\mathrm{rem}}(\tau_q; x_1) &:= \left\langle P^{(1),\tau_q}_{\ge 2^{k'-\ell}} f_\ell(x_1,\cdot), \varphi_p \right\rangle_{x_2} + \sum_{n \in \Z} c_p^{(n)}(\tau_q; x_1), \label{eq:c-rem}
\end{align}
where $c_p^{(n)}(\tau_q; x_1) := \langle \eta_{n,2^{k'-\ell}}^{\tau_q} *_{x_1} f_\ell(x_1,\cdot), \varphi_p \rangle_{x_2}$ and $\eta_{n,2^{k'-\ell}}^{\tau_q}$ has Fourier multiplier $\widehat{\eta_n}(2^{k'-\ell}(\xi_1 - \tau_q))$, together with the freezing error $\sum_{n \in \Z} (e^{\frac{\pi i}{2} n \delta(x)} - 1) c_p^{(n)}(\tau_q; x_1)$. Because $x \in E_2(p)$ implies $2^{k'(p)-\ell} |t(x) - \tau_q| \le 1$, for fixed $x$ the factors $|e^{\frac{\pi i}{2} n \delta(x)} - 1|$ sum geometrically over the active scales $k'$ to at most $\pi|n|$. On a 1-tile $p \in \cT_1(q)$, we apply Lemma~\ref{lem:freeze} with $\tau_q$ replaced by $\tau_p$ (so $|\delta| \le \frac{1}{2}$ and $|e^{\frac{\pi i}{2}n\delta} - 1| \le 2$). We refer to the contributions of $c_p^{\mathrm{pr}}$ and $c_p^{\mathrm{rem}}$ (plus freezing errors) briefly as $T^{\mathrm{pr}}$ and $T^{\mathrm{rem}}$.

%----------------------------------------------------------------------
\subsection{Fiberwise Mass Decomposition, Log-Free Tree Bound, and Hard Cutoff}\label{subsec:slice-tree}
%----------------------------------------------------------------------

For coarse tiles $Q = (I_Q, \Omega_Q)$ in band $\ell$, write $Q_1 \le Q_2$ if $\ell(Q_1) = \ell(Q_2)$, $I_{Q_1} \subset I_{Q_2}$, and $\Omega_{Q_2} \subset \Omega_{Q_1}$ (and $p \le Q$ if $Q_p \le Q$). Set $E_2^*(Q; x_1) := \{x_2 \in \R : \ell(x_1,x_2) = \ell(Q) \text{ and } t(x_1,x_2)^2 \in \Omega_Q\}$. At each fixed $x_1 \in \R$, define the fiberwise Lacey--Thiele tile mass
\begin{equation}\label{eq:mass-def}
\mathrm{mass}(p; x_1) := \sup_{Q \ge p}\; \sup_{k \ge 0}\; 2^{-5k}\, \frac{\bigl| E_2^*(Q; x_1) \cap G'_{x_1} \cap 2^k I_Q \bigr|}{|2^k I_Q|}.
\end{equation}
For any 1D 2-tree $\cT_2(q)$ in band $\ell$ with top $q = (I_q, \xi_q)$ ($\tau_q = \sqrt{\xi_q}$), define the 1D BMO fiber energies
\[
e_{\mathrm{pr}}(\cT_2(q); x_1) := \sup_{I \subset I_q} \left( \frac{1}{|I|} \sum_{\substack{p \in \cT_2(q) \\ I_p \subset I}} \left| c_p^{\mathrm{pr}}(\tau_q; x_1) \right|^2 \right)^{1/2},
\]
\begin{multline*}
e_{\mathrm{rem}}(\cT_2(q); x_1) := \sup_{I \subset I_q} \left( \frac{1}{|I|} \sum_{\substack{p \in \cT_2(q) \\ I_p \subset I}} \left| c_p^{\mathrm{rem}}(\tau_q; x_1) \right|^2 \right)^{1/2} \\
+ \sum_{n \in \Z} (1+|n|) \sup_{I \subset I_q} \left( \frac{1}{|I|} \sum_{\substack{p \in \cT_2(q) \\ I_p \subset I}} \left| c_p^{(n)}(\tau_q; x_1) \right|^2 \right)^{1/2},
\end{multline*}
and $e_{\mathrm{tot}} := e_{\mathrm{pr}} + e_{\mathrm{rem}}$. Both $e_{\mathrm{pr}}$ and $e_{\mathrm{rem}}$ are invariant under parabolic rescaling $D_\ell$: writing $I_p^{(\ell)} = 2^{-2\ell} I_p^{(0)}$ and $\varphi_p^{(\ell)}(x_2) = 2^{\ell} \varphi_p^{(0)}(2^{2\ell} x_2)$ gives $c_p^{(\ell)}(x_1) = 2^{-\ell} c_p^{(0)}(2^\ell x_1)$, so $|I_q^{(\ell)}|^{-1}\sum |c_p^{(\ell)}(x_1)|^2 = |I_q^{(0)}|^{-1}\sum |c_p^{(0)}(2^\ell x_1)|^2$.

Define the fiber bilinear form on any tile collection $\cT$ at $x_1 \in \R$ by
\[
\Lambda_{\cT}(f, g; x_1) := \int_{\R} \sum_{p \in \cT} \1_{E_2(p; x_1)}(x_2) \left\langle P^{(1),t(x)}_{< 2^{k'(p)-\ell(p)}} f_{\ell(p)}(x_1,\cdot), \varphi_p \right\rangle_{x_2} \widetilde{\varphi}_p(x_2)\, \overline{g(x_1,x_2)}\1_{G'_{x_1}}(x_2)\, dx_2.
\]

\begin{proposition}[Fiberwise Mass Decomposition]\label{prop:mass}
At each $x_1 \in \R$, the active tile collection admits a partition $\bA(x_1) = \bigsqcup_{\mu} \bM_\mu(x_1)$ over dyadic $\mu \in (0,1]$ (independent of $f$ except through $G'$ and independent of any energy decomposition), together with a collection of coarse mass trees $\bT_\mu(x_1)$ covering $\bM_\mu(x_1) = \bigcup_{Q \in \bT_\mu(x_1)} \cT(Q)$ (where $\cT(Q) := \{p \in \bM_\mu(x_1) : p \le Q\}$), such that:
\begin{enumerate}[label=(\arabic*)]
\item $\mathrm{mass}(p; x_1) \le \mu$ for every $p \in \bM_\mu(x_1)$;
\item the integrated mass-tree top length satisfies
\begin{equation}\label{eq:mass-count}
M(\mu) := \int_{\R} \sum_{Q \in \bT_\mu(x_1)} |I_Q|\, dx_1 \lesssim \mu^{-1} |G'|.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
At each fixed $x_1 \in \R$, apply the 1D mass lemma of Lacey and Thiele~\cite{LaceyThiele2000} from highest dyadic $\mu \in (0,1]$ downward. Every surviving tile $p$ with $\mathrm{mass}(p; x_1) > \mu/2$ admits a coarse tile $Q \ge p$ and an integer $k \ge 0$ with $|E_2^*(Q; x_1) \cap G'_{x_1} \cap 2^k I_Q| > 2^{5k-1}\mu |2^k I_Q|$. For fixed $k$, the maximal such coarse tiles $Q$ satisfy $\sum |I_Q| \lesssim 2^{-5k}\mu^{-1}|G'_{x_1}|$ by a Vitali selection, because the stopping sets $E_2^*(Q; x_1)$ of coarse tiles in different bands, or in the same band with disjoint $\Omega_Q$, are pairwise disjoint. Collecting all such maximal $Q$ over $k \ge 0$ into $\bT_\mu(x_1)$ and removing $\cT(Q)$ into $\bM_\mu(x_1)$ leaves all remaining tiles with mass $\le \mu/2$, and integrating $\sum_{Q \in \bT_\mu(x_1)} |I_Q| \lesssim \mu^{-1}|G'_{x_1}|$ over $x_1 \in \R$ yields~\eqref{eq:mass-count}.
\end{proof}

\begin{proposition}[Log-Free 1D Tree Bound and Hard $O(\lambda)$ Cutoff for $T^{\mathrm{pr}}$]\label{prop:slice-tree}
Let $|g| \le \1_{G'}$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{(Log-free tree bound for arbitrary tree subsets):} Fix $x_1 \in \R$ and a band $\ell$. Let $\cT = \cT_1 \sqcup \cT_2$ be \emph{any} finite collection of tiles in band $\ell$ with a common top $(I_q, \xi_q)$ ($I_p \subset I_q$ for all $p \in \cT$, $\xi_q \in 3\omega_{p,\mathrm{hi}}$ on $\cT_2$, $\xi_q \in \Omega_p \setminus 3\omega_{p,\mathrm{hi}}$ on $\cT_1$) such that $\sup_{p \in \cT} \mathrm{mass}(p; x_1) \le \mu$, $e_{\mathrm{tot}}(\cT_2; x_1) \le e$, and every singleton $p \in \cT_1$ satisfies $e_{\mathrm{tot}}(\{p\}; x_1) \le e$. Then
\begin{equation}\label{eq:lt-tree}
\left| \Lambda_{\cT}(f, g; x_1) \right| \lesssim |I_q|\, e\, \mu.
\end{equation}
\item \emph{(Hard $O(\lambda)$ cutoff for $T^{\mathrm{pr}}$):} If $\Omega_{p_0} \supset \{M^{(2)}((\sum_{\ell \in \Z} (C^{(1)} f_\ell + |f_\ell|)^2)^{1/2}) > \lambda\}$, then every active 2-tree $\cT_2(q) \subset \bA(x_1)$ satisfies $e_{\mathrm{pr}}(\cT_2(q); x_1) \lesssim \lambda$ uniformly in $x_1$ and $q$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By parabolic rescaling invariance, take $\ell = 0$. On $\cT_2$, apply Lemma~\ref{lem:freeze} with $\tau_q = \sqrt{\xi_q}$, writing $c_p(x_1) := c_p^{\mathrm{pr}}(\tau_q; x_1) - c_p^{\mathrm{rem}}(\tau_q; x_1)$ plus the freezing error $\sum_{n\in\Z}(e^{\frac{\pi i}{2}n\delta(x)}-1) c_p^{(n)}(\tau_q; x_1)$; on each $p \in \cT_1$, apply Lemma~\ref{lem:freeze} with $\tau_p$. Every $p \in \cT$ satisfies $|c_p(x_1)| + \sum_{n\in\Z}(1+|n|)|c_p^{(n)}(x_1)| \le e|I_p|^{1/2}$.

Let $\cJ$ be the partition of $\R$ into maximal dyadic intervals $J$ such that $3J$ contains no $I_p$ ($p \in \cT$). For each $J \in \cJ$, split $\cT$ into $\cT_{\le}(J) := \{p \in \cT : |I_p| \le |J|\}$, $\cT_{=}(J) := \{p \in \cT : |I_p| \in \{2|J|, 4|J|, 8|J|\}\}$, and $\cT_{\ge}(J) := \{p \in \cT : |I_p| \ge 16|J|\}$. None of the estimates below assume any convexity of $\cT$:
\begin{itemize}
\item \emph{Small tiles $\cT_{\le}(J)$:} Since $3J$ contains no $I_p$, every $p \in \cT_{\le}(J)$ satisfies $\dist(J, I_p) \ge |J|$. At each fixed scale $|I_p| = 2^{-s}|J|$ ($s \ge 0$), since $\xi_q \in \Omega_p$ there are at most $O(1)$ possible intervals $\omega_{p,\mathrm{hi}}$; fixing one frequency class $\omega_s$ (hence a single set $E_2(\omega_s; x_1)$), let $p_* \in \cT_{\le}(J)$ minimize $D_s := \dist(J, I_{p_*}) \ge |J|$ at scale $s$. Rapid decay of $\widetilde{\varphi}_p$ gives $\sum_{|I_p|=2^{-s}|J|} |c_p(x_1)\widetilde{\varphi}_p(x_2)| \lesssim e(D_s/|I_{p_*}|)^{-19}$ for all $x_2 \in J$ (and the same for the freezing error), while $J \subset 2^k I_{p_*}$ with $2^k \approx D_s/|I_{p_*}|$ and $\mathrm{mass}(p_*; x_1) \le \mu$ (applied to $Q_{p_*}$) yield $|E_2(\omega_s; x_1) \cap G'_{x_1} \cap J| \lesssim \mu (D_s/|I_{p_*}|)^5 D_s$. Multiplying gives $\lesssim e\,\mu\, 2^{-14s}|J|(D_s/|J|)^{-13}$ when $J \subset 5I_q$, and $\lesssim e\,\mu\,(|I_{p_*}|/|I_q|)^{14}|I_q|(\dist(J,I_q)/|I_q|)^{-13}$ when $J \not\subset 5I_q$ (where $|J| \approx \dist(J,I_q) \ge 2|I_q|$). Summing over $s \ge 0$, the $O(1)$ frequency classes, and all $J \in \cJ$ yields $\lesssim e\,\mu\,|I_q|$.
\item \emph{Intermediate scales $\cT_{=}(J)$:} There are at most $3$ scales $|I_p| \in \{2|J|, 4|J|, 8|J|\}$; the identical closest-tile estimate (with $D := \dist(J,I_{p_*}) \ge 0$ and $2^k \approx 1 + D/|I_{p_*}|$) gives $\lesssim e\,\mu\,|J|(1 + D/|J|)^{-13}$ per $J$, summing over $J \in \cJ$ (with $|J| \le |I_q|/2$) to $\lesssim e\,\mu\,|I_q|$.
\item \emph{Large tiles $\cT_{\ge}(J)$:} If $J \not\subset 5I_q$, maximality of $J$ gives $3\widehat{J} \cap I_q \ne \emptyset$, hence $|J| \ge \frac{1}{4}\dist(J,I_q) \ge \frac{1}{2}|I_q|$ and $\cT_{\ge}(J) = \emptyset$. For $J \subset 5I_q$, maximality yields $p_0 \in \cT$ with $I_{p_0} \subset 3\widehat{J}$ ($|I_{p_0}| \le 4|J|$), so there exists a coarse tile $Q' \ge p_0$ (in the fixed grid) with $|I_{Q'}| = 4|J|$, $J \subset 8 I_{Q'}$, and $\xi_q \in \Omega_{Q'} \subset \Omega_{p_0}$. By $\mathrm{mass}(p_0; x_1) \le \mu$, $|E_2^*(Q'; x_1) \cap G'_{x_1} \cap J| \lesssim \mu|J|$. Moreover, every $p \in \cT_{\ge}(J)$ has $|I_p| \ge 16|J| = 4|I_{Q'}|$, so $|\Omega_p| \le \frac{1}{4}|\Omega_{Q'}|$ and $\xi_q \in \Omega_p$ force $\Omega_p \subset \Omega_{Q'}$, hence $E_2(p; x_1) \subset E_2^*(Q'; x_1)$.
  \begin{itemize}
  \item For 1-tiles $p \in \cT_1 \cap \cT_{\ge}(J)$: because $\xi_q \in \Omega_p \setminus 3\omega_{p,\mathrm{hi}}$, every $\xi_2 \in \omega_{p,\mathrm{hi}}$ satisfies $|\xi_q - \xi_2| \in [|I_p|^{-1}, 2^{14}|I_p|^{-1}]$, so for each $x_2 \in J$ at most $15$ scales can satisfy $t(x_1,x_2)^2 \in \omega_{p,\mathrm{hi}}$. Each scale contributes $\lesssim e$ pointwise, so integrating over $J \cap E_2^*(Q'; x_1) \cap G'_{x_1}$ yields $\lesssim e\,\mu\,|J|$.
  \item For the freezing error on $\cT_2 \cap \cT_{\ge}(J)$: fix $x_2 \in J \cap E_2^*(Q'; x_1)$. At each scale $k'$, spatial decay of $\widetilde{\varphi}_p$ gives
  \[
  \sum_{p \in \cT_2,\ |I_p| = 2^{k'}} |c_p^{(n)}(x_1)\widetilde{\varphi}_p(x_2)| \lesssim \sup_{p \in \cT_2} |I_p|^{-1/2}|c_p^{(n)}(x_1)|,
  \]
  while the factors $|e^{\frac{\pi i}{2}n\delta(x)}-1|$ sum over the scales with $x \in E_2(p)$ to at most $\pi|n|$. Summing over $n \in \Z$ yields the pointwise bound $\lesssim e$, hence integral $\lesssim e\,\mu\,|J|$.
  \item For the main term on $\cT_2 \cap \cT_{\ge}(J)$: split $\cT_2$ into $3$ sub-classes according to the position of $\xi_q \in 3\omega_{p,\mathrm{hi}}$ and into $5$ congruence classes of $k'(p) \bmod 5$. Modulate out $e^{2\pi i\xi_q x_2}$ and set $F_q := \sum_{p \in \cT_2} c_p(x_1)\psi_p$, where $\psi_p(x_2) := e^{-2\pi i\xi_q x_2}\widetilde{\varphi}_p(x_2)$ has Fourier support in $\{-(c+2)\cdot 2^{-k'} \le \eta_2 \le -(c-2)\cdot 2^{-k'}\}$ (pairwise disjoint annuli across scales). On each sub-class, the condition $t(x_1,x_2)^2 \in \omega_{p,\mathrm{hi}}$ cuts out an interval of scales $r(x_1,x_2) \le |I_p| \le R(x_1,x_2)$, so applying smooth frequency cutoffs at scales $\max(16|J|, r)$ and $R$ to $F_q$ (plus $O(1)$ boundary scales bounded pointwise by $Ce$) recovers the sub-sum over $\cT_2 \cap \cT_{\ge}(J)$ for \emph{any} subset $\cT_2$:
  \[
  \sup_{x_2 \in J} \left| \sum_{p \in \cT_2 \cap \cT_{\ge}(J)} \1_{E_2(p; x_1)}(x_2)\, c_p(x_1)\,\psi_p(x_2) \right|
  \lesssim \inf_{y_2 \in J} M^{(2)}(F_q)(y_2) + e.
  \]
  Integrating over $J \cap E_2^*(Q'; x_1) \cap G'_{x_1}$ (measure $\lesssim \mu|J|$), summing over all pairwise disjoint $J \subset 5I_q$, and applying Cauchy--Schwarz and $\|M^{(2)}\|_{L^2\to L^2} \lesssim 1$ yields
  \begin{align*}
  \sum_{J \subset 5I_q} \int_{J \cap E_2^*(Q'; x_1) \cap G'_{x_1}} \cdots\, dx_2
  &\lesssim \mu \int_{5I_q} \bigl(M^{(2)}(F_q) + e\bigr)\, dy_2 \\
  &\lesssim \mu |I_q|^{1/2} \|F_q\|_{L^2(\R)} + e\,\mu\,|I_q|
  \lesssim e\,\mu\,|I_q|,
  \end{align*}
  using Plancherel across the disjoint frequency annuli and Schwartz decay within each scale to bound $\|F_q\|_{L^2(\R)}^2 \lesssim \sum_{p \in \cT_2} |c_p(x_1)|^2 \le e^2 |I_q|$.
  \end{itemize}
\end{itemize}
Combining all three regimes proves~\eqref{eq:lt-tree}.

(2) Fix $x_1$ and a band $\ell$; set $u(x_2) := e^{-2\pi i \xi_q x_2} P^{(1),\tau_q} f_\ell(x_1,x_2)$, so
\[
|u(x_2)| \le \frac{1}{2}\bigl(C^{(1)} f_\ell + |f_\ell|\bigr)(x_1,x_2) \le \left(\sum_{\ell' \in \Z} \bigl(C^{(1)} f_{\ell'} + |f_{\ell'}|\bigr)^2\right)^{1/2}(x_1,x_2).
\]
Perform the 1D dyadic Calder\'on--Zygmund decomposition $u = g_1 + b_1$ on the maximal dyadic intervals $J_m$ (in the grid of the $I_p$) contained in $\{x_2 : M^{(2)}((\sum_{\ell' \in \Z} (C^{(1)} f_{\ell'} + |f_{\ell'}|)^2)^{1/2})(x_1,x_2) > \lambda\} \subset \Omega_{p_0, x_1}$, so $|g_1| \le 2\lambda$ everywhere, $\int_{J_m} b_{1,m} = 0$, and $\|b_{1,m}\|_{L^1(J_m)} \le 4\lambda |J_m|$. Every active tile $p \in \cT_2(q)$ satisfies $I_p \not\subset \Omega_{p_0, x_1}$, so no $J_m$ contains $I_p$ (if $J_m$ meets $I_p$, then $J_m \subsetneq I_p$). For any $I \subset I_q$, splitting $g_1$ into $g_1\1_{3I}$ and outer annuli, and using $\int_{J_m} b_{1,m} = 0$ against the smooth derivative of $\psi_p(x_2) := e^{-2\pi i \xi_q x_2}\varphi_p(x_2)$ for $|J_m| < |I_p|$ (and Schwartz decay off $I_p$ for $J_m \not\subset 3I_p$) yields $|I|^{-1}\sum_{p \in \cT_2(q),\, I_p \subset I} |\langle u, \psi_p \rangle|^2 \lesssim \lambda^2$.
\end{proof}

%======================================================================
\section{Global 2D Energy Decomposition and Zero-Log Fiber Energy Count}\label{sec:2d-energy}
%======================================================================

In this section we construct the fiberwise energy decomposition for $T^{\mathrm{pr}}$ (Proposition~\ref{prop:decomp-pr}). Throughout Sections~\ref{subsec:parabolic-split}--\ref{subsec:fiber-decomp}, fix a band $\ell$ and work at unit parabolic scale, writing $f_\ell$ for $\widetilde{f}_\ell$ (with $\supp \widehat{f_\ell} \subset [1,2] \times [1,4]$).

%----------------------------------------------------------------------
\subsection{Sharp Parabolic Half-Plane Splitting of \texorpdfstring{$c_p^{\mathrm{pr}}$}{c\_p\^{}pr}}\label{subsec:parabolic-split}
%----------------------------------------------------------------------

Define the sharp $L^2$ parabolic half-plane projections
\begin{equation}\label{eq:gl-hl}
g_\ell := P_{\{\xi_1 > \sqrt{\xi_2}\}} f_\ell,
\qquad
h_\ell := f_\ell - g_\ell = P_{\{\xi_1 \le \sqrt{\xi_2}\}} f_\ell,
\end{equation}
so that $\|g_\ell\|_{L^2(\R^2)} \le \|f_\ell\|_{L^2(\R^2)}$ and $\|h_\ell\|_{L^2(\R^2)} \le \|f_\ell\|_{L^2(\R^2)}$ by Plancherel. Fix an even, real-valued Schwartz function $\Psi \in \mathcal{S}(\R)$ with $\widehat{\Psi} \equiv 1$ on $[-1300, 1300]$ and $\supp(\widehat{\Psi}) \subset [-2600, 2600]$, and define the smooth horizontal packet coefficients
\begin{equation}\label{eq:ctilde-def}
\widetilde{c}_p(x_1) := \left\langle \bigl(\Psi_{2^{k'}}^{\tau_p} *_{x_1} g_\ell\bigr)(x_1,\cdot),\, \varphi_p \right\rangle_{x_2}, \qquad
\Psi_{2^{k'}}^{\tau_p}(v) := 2^{-k'} e^{2\pi i \tau_p v} \Psi(2^{-k'} v).
\end{equation}
Also define the Whitney squares along the parabola
\[
Q_{\omega_p}^{**} := \bigl\{ 50\cdot 2^{-k'} \le \xi_1 - \sqrt{\xi_2} \le 4000\cdot 2^{-k'},\; \xi_2 \in \omega_{p,\mathrm{lo}} \bigr\},
\]
which have $O(1)$ overlap in $\R^2$ across all scales $k' \ge 13$.

\begin{proposition}[Sharp Parabolic Splitting of $c_p^{\mathrm{pr}}$]\label{prop:parabolic-split}
For every 1D 2-tree $\cT_2(q)$ at unit scale ($\tau_q = \sqrt{\xi_q}$) and every tile $p \in \cT_2(q)$ of scale $2^{k'}$ ($k' \ge 13$),
\begin{equation}\label{eq:pr-3term}
c_p^{\mathrm{pr}}(\tau_q; x_1)
= \langle h_\ell(x_1,\cdot), \varphi_p \rangle_{x_2} + \widetilde{c}_p(x_1) + r_p^{**}(\tau_q; x_1),
\end{equation}
where $r_p^{**}(\tau_q; x_1)$ is majorized pointwise independently of $\tau_q$ by a nonnegative quantity $b_p^{**}(x_1)$ satisfying
\begin{equation}\label{eq:b-star-L2}
\int_{\R} \sum_{p} \left| b_p^{**}(x_1) \right|^2 dx_1 \lesssim \|f_\ell\|_{L^2(\R^2)}^2.
\end{equation}
\end{proposition}

\begin{proof}
For $\xi_2 \in \omega_{p,\mathrm{lo}}$, Lemma~\ref{lem:freeze}(1) gives $120\cdot 2^{-k'} \le \tau_q - \sqrt{\xi_2} \le 1150\cdot 2^{-k'}$ and $|\tau_p - \tau_q| \le 2^{-k'}$. Compare $\1_{(-\infty,\tau_q)}(\xi_1)$ with $\1_{\{\xi_1 \le \sqrt{\xi_2}\}} + \widehat{\Psi}(2^{k'}(\xi_1 - \tau_p))\1_{\{\xi_1 > \sqrt{\xi_2}\}}$ on $\xi_2 \in \omega_{p,\mathrm{lo}}$, setting $u := \xi_1 - \sqrt{\xi_2}$:
\begin{itemize}
\item if $u \le 0$, then $\1_{\{u \le 0\}} = 1$, $\1_{\{u > 0\}} = 0$, and $\xi_1 \le \sqrt{\xi_2} < \tau_q$, so both equal $1$;
\item if $0 < u < 50\cdot 2^{-k'}$, then $\xi_1 < \tau_q$ and $|\xi_1 - \tau_p| \le 1151\cdot 2^{-k'} < 1300\cdot 2^{-k'}$, so $\widehat{\Psi} = 1$ and both equal $1$;
\item if $u > 4000\cdot 2^{-k'}$, then $\xi_1 > \tau_q$ and $\xi_1 - \tau_p > 2849\cdot 2^{-k'} > 2600\cdot 2^{-k'}$, so $\widehat{\Psi} = 0$ and both equal $0$.
\end{itemize}
Thus their difference is supported strictly inside $Q_{\omega_p}^{**} \subset \{\xi_1 > \sqrt{\xi_2}\}$, where it equals $(\1_{(-\infty,\tau_q)}(\xi_1) - \widehat{\Psi}(2^{k'}(\xi_1 - \tau_p)))\1_{Q_{\omega_p}^{**}}(\xi_1,\xi_2)$. Applying this multiplier identity to $f_\ell$ and pairing with $\varphi_p$ establishes~\eqref{eq:pr-3term} with
\[
r_p^{**}(\tau_q; x_1) := \bigl(P^{(1),\tau_q} a_p^{**}\bigr)(x_1) - \bigl(\Psi_{2^{k'}}^{\tau_p} *_{x_1} a_p^{**}\bigr)(x_1),
\qquad
a_p^{**}(y_1) := \left\langle (P_{Q_{\omega_p}^{**}} f_\ell)(y_1,\cdot), \varphi_p \right\rangle_{x_2}.
\]
Hence $|r_p^{**}(\tau_q; x_1)| \le b_p^{**}(x_1) := C^{(1)} a_p^{**}(x_1) + |a_p^{**}(x_1)| + C M^{(1)} a_p^{**}(x_1)$ independently of $\tau_q$. By the $L^2(\R)$ boundedness of $C^{(1)}$ and $M^{(1)}$, the 1D Gabor frame bound in $x_2$, and $O(1)$ overlap of $\{Q_{\omega_p}^{**}\}$,
\[
\int_{\R} \sum_{p} \left| b_p^{**}(x_1) \right|^2 dx_1
\lesssim \sum_{\omega_p} \|P_{Q_{\omega_p}^{**}} f_\ell\|_{L^2(\R^2)}^2
\lesssim \|f_\ell\|_{L^2(\R^2)}^2. \qedhere
\]
\end{proof}

%----------------------------------------------------------------------
\subsection{Linear 2D Wave-Packet Expansion and Global 2D Energy Decomposition}\label{subsec:2d-energy}
%----------------------------------------------------------------------

Let $\cD$ be the standard dyadic grid on $\R$. A \emph{2D isotropic tile} is a pair $Q = (R_Q, \omega_Q)$, where $R_Q = I_1(Q) \times I_2(Q)$ is a dyadic square of side $2^{k'(Q)}$ ($13 \le k'(Q) \le K$, $I_1(Q) \in \cD$, $I_2(Q)$ in the fixed shifted grid of $I_p$, $|R_Q| = 2^{2k'(Q)}$) and $\omega_Q = (\omega_{Q,\mathrm{hi}}, \omega_{Q,\mathrm{lo}})$ is a $c$-separated frequency pair of scale $2^{-k'(Q)}$ with coarse interval $\Omega_Q$ of length $2^{14} 2^{-k'(Q)}$. Given $x_1 \in \R$ and a 1D tile $p = (I_p, \omega_p)$ of scale $2^{k'}$, let $Q(x_1, p) := (I_1(x_1, k') \times I_p, \omega_p)$ be the unique 2D tile with $x_1 \in I_1(x_1, k') \in \cD_{k'}$.

\begin{lemma}[Expansion of $\widetilde{c}_p(x_1)$ into Linear 2D Wave Packets]\label{lem:x1-expand}
There exists a family of $L^2(\R^2)$-normalized 2D wave packets $\{\Psi_Q^{(n)}\}_{n \in \Z}$ indexed by 2D tiles $Q$ such that, uniformly in $n \in \Z$ and $Q = (I_1 \times I_p, \omega_p)$ of scale $2^{k'}$:
\begin{enumerate}[label=(\arabic*)]
\item $\Psi_Q^{(n)}(y_1,y_2) = \psi_{Q,1}^{(n)}(y_1)\varphi_p(y_2)$ with
\[
|\psi_{Q,1}^{(n)}(y_1)| \lesssim 2^{-k'/2}\Bigl(1 + \frac{|y_1 - c(I_1)|}{2^{k'}}\Bigr)^{-40}, \qquad
\supp\bigl(\widehat{\psi_{Q,1}^{(n)}}\bigr) \subset [\tau_p - 2600\cdot 2^{-k'},\, \tau_p + 2600\cdot 2^{-k'}];
\]
\item setting $a_Q^{(n)} := |R_Q|^{-1/2}\langle g_\ell, \Psi_Q^{(n)} \rangle_{L^2(\R^2)}$, for every $x_1 \in I_1$ and $Q = Q(x_1,p)$ we have
\begin{equation}\label{eq:ctilde-expand}
\left| \widetilde{c}_p(x_1) \right|^2 \le 3 |I_p| \sum_{n \in \Z} (1+|n|)^{-20} \left| a_{Q(x_1,p)}^{(n)} \right|^2.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $\rho \in C_c^\infty((-1,1))$ with $\rho \equiv 1$ on $[-\frac{1}{2},\frac{1}{2}]$. For $x_1 \in I_1$, set $s := 2^{-k'}(x_1 - c(I_1)) \in [-\frac{1}{2},\frac{1}{2}]$ and $u := 2^{-k'}(c(I_1) - y_1)$, so $2^{-k'}(x_1 - y_1) = s + u$. Expanding $s \mapsto \rho(s)\Psi(s + u)$ as a Fourier series on $[-1,1]$ gives $\Psi(s + u) = \sum_{n\in\Z} e^{\pi i n s} \Psi^{(n)}(u)$ for $|s| \le \frac{1}{2}$, where $\Psi^{(n)}(u) := \frac{1}{2}\int_{-1}^1 \rho(s)\Psi(s+u) e^{-\pi i n s}\,ds$. Taking the Fourier transform in $u$ yields
\[
\widehat{\Psi^{(n)}}(\xi) = \frac{1}{2} \widehat{\Psi}(\xi) \int_{-1}^1 \rho(s) e^{-2\pi i(\frac{n}{2} - \xi)s}\, ds = \frac{1}{2}\widehat{\Psi}(\xi)\, \widehat{\rho}\!\left(\frac{n}{2} - \xi\right).
\]
Hence $\supp(\widehat{\Psi^{(n)}}) \subset \supp(\widehat{\Psi}) \subset [-2600, 2600]$ identically, and since $\widehat{\rho} \in \mathcal{S}(\R)$ while $|\xi| \le 2600$, every derivative satisfies $|\partial_\xi^\alpha \widehat{\Psi^{(n)}}(\xi)| \lesssim_{M,\alpha} (1+|n|)^{-M}$, giving $|\Psi^{(n)}(u)| \lesssim (1+|n|)^{-20}(1+|u|)^{-40}$. Defining
\[
\psi_{Q,1}^{(n)}(y_1) := 2^{-k'/2}(1+|n|)^{20} e^{2\pi i \tau_p y_1} \overline{\Psi^{(n)}\bigl(2^{-k'}(c(I_1) - y_1)\bigr)}
\]
and $\Psi_Q^{(n)}(y_1,y_2) := \psi_{Q,1}^{(n)}(y_1)\varphi_p(y_2)$ satisfies (1). Substituting the expansion of $\Psi(s+u)$ into
\[
\widetilde{c}_p(x_1) = 2^{-k'} e^{2\pi i\tau_p x_1}\iint_{\R^2} g_\ell(y_1,y_2)\, e^{-2\pi i\tau_p y_1}\, \Psi(s+u)\,\overline{\varphi_p(y_2)}\,dy_1\,dy_2
\]
yields
\[
\widetilde{c}_p(x_1) = e^{2\pi i\tau_p x_1} |I_p|^{1/2} \sum_{n \in \Z} e^{\pi i n s} (1+|n|)^{-20} a_{Q(x_1,p)}^{(n)}.
\]
Cauchy--Schwarz in $n$ (with $\sum_{n\in\Z}(1+|n|)^{-20} \le 3$) proves~\eqref{eq:ctilde-expand}.
\end{proof}

Fix $n \in \Z$ and drop the superscript $(n)$, writing $\Psi_Q := \Psi_Q^{(n)}$ and $a_Q := a_Q^{(n)}$. Restricting to a finite spatial box $[-2^M, 2^M]^2$ makes the set of all 2D tiles finite (all constants below are independent of $M$ and $K$).

A \emph{2D tree} with top $T = (R_T, \xi_T)$ ($R_T$ a dyadic square of side $2^{13} \le \side(R_T) \le 2^K$, $\xi_T \in [1,4]$) is a collection $\cT(T)$ of 2D tiles $Q$ with $R_Q \subset R_T$ and $\xi_T \in \Omega_Q$; we partition $\cT(T) = \cT_1(T) \sqcup \cT_2(T)$ by
\[
\cT_2(T) := \bigl\{ Q \in \cT(T) : \xi_T \in 7\omega_{Q,\mathrm{hi}} \bigr\}, \qquad
\cT_1(T) := \bigl\{ Q \in \cT(T) : \xi_T \in \Omega_Q \setminus 7\omega_{Q,\mathrm{hi}} \bigr\}.
\]
(Since $k' \le K$, $\xi_T$ need only range over the finite set of centers of dyadic intervals of length $2^{-K}$ in $[1,4]$.) Note the enlarged factor $7\omega_{Q,\mathrm{hi}}$ in the 2-tree condition; this margin absorbs a frequency shift of size $2^{15} 2^{-k'(Q)}$ after dropping $15$ scales in Proposition~\ref{prop:fiber-decomp}.

Because the modulation curve $(\sqrt{\xi}, \xi)$ is one-parameter, the frequency intervals $\omega_{Q,\mathrm{lo}}$ of 2D 2-trees obey a one-dimensional ordering, allowing the Lacey--Thiele energy decomposition to be carried out globally in $(x_1,x_2)$:

\begin{proposition}[Global 2D Lacey--Thiele Energy Decomposition]\label{prop:2d-energy}
Partition all 2D tiles from highest dyadic $\epsilon > 0$ downward into $\bigsqcup_{\epsilon} \bE_{2D,\epsilon}$ as follows: at level $\epsilon$, repeatedly select among all surviving 2D 2-trees $\cT_2(T)$ satisfying $\sum_{Q \in \cT_2(T)} |a_Q|^2 |R_Q| > \frac{\epsilon^2}{4} |R_T|$ one with \emph{minimal} (leftmost) top frequency $\xi_T$, record $T \in \bT_{2D,\epsilon}$, and remove the entire surviving tree $\cT(T) = \cT_1(T) \sqcup \cT_2(T)$ into $\bE_{2D,\epsilon}$. Then for every dyadic $\epsilon > 0$:
\begin{enumerate}[label=(\arabic*)]
\item \emph{(Global tree area):}
\begin{equation}\label{eq:2d-bessel}
\sum_{T \in \bT_{2D,\epsilon}} |R_T| \lesssim \epsilon^{-2} \|g_\ell\|_{L^2(\R^2)}^2.
\end{equation}
\item \emph{(2D Carleson packing bound on $\bE_{2D,\epsilon}$):} For every dyadic square $R_0$ and every $\xi_0 \in [1,4]$, the 2D 2-tree $\cU := \{Q \in \bE_{2D,\epsilon} : R_Q \subset R_0,\, \xi_0 \in 7\omega_{Q,\mathrm{hi}}\}$ satisfies
\begin{equation}\label{eq:2d-carleson}
\sup_{R \subset R_0} \frac{1}{|R|} \sum_{\substack{Q \in \cU \\ R_Q \subset R}} |a_Q|^2 |R_Q| \le \epsilon^2.
\end{equation}
In particular, $|a_Q| \le \epsilon$ for every $Q \in \bE_{2D,\epsilon}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(2) Every tile in $\bE_{2D,\epsilon}$ survived level $2\epsilon$, where the selection terminated only when no surviving 2D 2-tree had energy exceeding $\frac{(2\epsilon)^2}{4}|R| = \epsilon^2|R|$. Applying this to every dyadic sub-square $R \subset R_0$ proves~\eqref{eq:2d-carleson}.

(1) First verify two geometric properties for the separated tiles ($\omega_{Q,\mathrm{lo}} = \omega_{Q,\mathrm{hi}} - c\, 2^{-k'}$ with fixed $c \in [512, 2048)$):
\begin{itemize}
\item \emph{Intra-tree frequency disjointness:} If $Q \in \cT_2(T)$ has scale $k'$, then $|\xi_T - c(\omega_{Q,\mathrm{hi}})| \le \frac{7}{2} 2^{-k'}$, so every $\xi_2 \in \omega_{Q,\mathrm{lo}}$ satisfies $\xi_T - \xi_2 \in [(c-4)2^{-k'},\, (c+4)2^{-k'}]$. Since $\frac{c+4}{2} < c - 4$ (as $c \ge 512$), any two tiles in $\cT_2(T)$ of distinct scales have disjoint $\omega_{Q,\mathrm{lo}}$; at the same scale, distinct $\omega_{Q,\mathrm{hi}}$ have disjoint translates $\omega_{Q,\mathrm{lo}}$.
\item \emph{2D strong disjointness:} Suppose $Q_1 \in \cT_2(T_1)$ and $Q_2 \in \cT_2(T_2)$ satisfy $k_1 := k'(Q_1) < k'(Q_2) =: k_2$ and $\omega_{Q_1,\mathrm{lo}} \cap \omega_{Q_2,\mathrm{lo}} \ne \emptyset$, so $\omega_{Q_2,\mathrm{lo}} \subsetneq \omega_{Q_1,\mathrm{lo}}$ and $T_1 \ne T_2$. Picking $\xi_2 \in \omega_{Q_2,\mathrm{lo}}$, we have $\xi_{T_1} - \xi_2 \ge (c-4)2^{-k_1}$ and $\xi_{T_2} - \xi_2 \le (c+4)2^{-k_2} \le \frac{c+4}{2}2^{-k_1} < (c-4)2^{-k_1}$, hence $\xi_{T_2} < \xi_{T_1}$ and $\xi_{T_2}$ lies between $\omega_{Q_1,\mathrm{lo}}$ and $\xi_{T_1} \in 7\omega_{Q_1,\mathrm{hi}}$, so $\xi_{T_2} \in \Omega_{Q_1}$. Because $T_2$ had strictly smaller top frequency than $T_1$, $T_2$ was selected \emph{before} $T_1$; if $R_{Q_1} \cap R_{T_2} \ne \emptyset$, then $|R_{Q_1}| < |R_{Q_2}| \le |R_{T_2}|$ would force $R_{Q_1} \subset R_{T_2}$ and hence $Q_1 \in \cT_1(T_2)$ would already have been removed with $T_2$, a contradiction. Therefore $R_{Q_1} \cap R_{T_2} = \emptyset$.
\end{itemize}

Set $\bP := \bigsqcup_{T \in \bT_{2D,\epsilon}} \cT_2(T)$ and $c_Q := \langle g_\ell, \Psi_Q \rangle = a_Q |R_Q|^{1/2}$, so $|c_Q| \le \epsilon |R_Q|^{1/2}$ by (2), and
\[
\frac{\epsilon^2}{4}\sum_{T \in \bT_{2D,\epsilon}} |R_T| \le \sum_{Q \in \bP} |c_Q|^2.
\]
Expand
\[
\left\| \sum_{Q \in \bP} c_Q \Psi_Q \right\|_{L^2(\R^2)}^2 = \sum_{Q_1, Q_2 \in \bP} c_{Q_1} \overline{c_{Q_2}} \langle \Psi_{Q_1}, \Psi_{Q_2} \rangle_{L^2(\R^2)}.
\]
For \emph{same-scale pairs} ($k'(Q_1) = k'(Q_2) = k'$), $\langle \Psi_{Q_1}, \Psi_{Q_2} \rangle = 0$ unless $\omega_{Q_1,\mathrm{lo}} = \omega_{Q_2,\mathrm{lo}}$ (hence $\omega_{Q_1} = \omega_{Q_2}$), in which case $R_{Q_1}, R_{Q_2}$ are dyadic squares of side $2^{k'}$ and Schur's test against $(1 + \dist(R_{Q_1}, R_{Q_2})/2^{k'})^{-38}$ bounds the same-scale sum by $\lesssim \sum_{Q \in \bP} |c_Q|^2$.

For \emph{different-scale pairs} ($k'(Q_1) < k'(Q_2)$, doubled by symmetry), $\langle \Psi_{Q_1}, \Psi_{Q_2} \rangle \ne 0$ forces $\omega_{Q_2,\mathrm{lo}} \subsetneq \omega_{Q_1,\mathrm{lo}}$ and $R_{Q_1} \cap R_{T_2} = \emptyset$ (where $Q_2 \in \cT_2(T_2)$). Moreover, for fixed $Q_2 \in \cT_2(T_2)$, any two distinct $Q_1, Q_1' \in \bP$ with $k'(Q_1), k'(Q_1') < k'(Q_2)$ and $\omega_{Q_2,\mathrm{lo}} \subsetneq \omega_{Q_1,\mathrm{lo}}, \omega_{Q_1',\mathrm{lo}}$ have either equal scale (hence equal $\omega$ and disjoint spatial squares) or nested $\omega_{\mathrm{lo}}$ (hence disjoint spatial squares by 2D strong disjointness). Thus the spatial squares $\{R_{Q_1}\}$ contributing to a fixed $Q_2$ are \emph{pairwise disjoint inside $\R^2 \setminus R_{T_2}$}. By the product decay in Lemma~\ref{lem:x1-expand}(1), convolving a scale-$2^{k_1}$ bump against a scale-$2^{k_2}$ bump ($k_1 < k_2$) in each coordinate yields
\[
\left| \langle \Psi_{Q_1}, \Psi_{Q_2} \rangle \right|
= \left| \langle \psi_{Q_1,1}, \psi_{Q_2,1} \rangle_{x_1} \right| \left| \langle \varphi_{p_1}, \varphi_{p_2} \rangle_{x_2} \right|
\lesssim \left( \frac{|R_{Q_1}|}{|R_{Q_2}|} \right)^{1/2} \left( 1 + \frac{\dist(R_{Q_1}, R_{Q_2})}{\side(R_{Q_2})} \right)^{-38}.
\]
Using $|c_{Q_1}||c_{Q_2}| \le \epsilon^2 |R_{Q_1}|^{1/2}|R_{Q_2}|^{1/2}$ and summing over the pairwise disjoint $R_{Q_1} \subset \R^2 \setminus R_{T_2}$ gives
\begin{align*}
\sum_{\substack{Q_1 \in \bP : k'(Q_1) < k'(Q_2) \\ \omega_{Q_2,\mathrm{lo}} \subsetneq \omega_{Q_1,\mathrm{lo}}}} |c_{Q_1}||c_{Q_2}||\langle \Psi_{Q_1}, \Psi_{Q_2}\rangle|
&\lesssim \epsilon^2 \iint_{\R^2 \setminus R_{T_2}} \left(1 + \frac{|y - c(R_{Q_2})|}{\side(R_{Q_2})}\right)^{-38} dy \\
&\lesssim \epsilon^2 |R_{Q_2}| \left(1 + \frac{\dist(R_{Q_2}, \partial R_{T_2})}{\side(R_{Q_2})}\right)^{-36}.
\end{align*}
Summing over $Q_2 \in \cT_2(T_2)$ with $L := \side(R_{T_2})$, at each dyadic scale $s = 2^{k_2} \le L$ there are at most $7$ choices of $\omega_{Q_2,\mathrm{hi}}$ with $\xi_{T_2} \in 7\omega_{Q_2,\mathrm{hi}}$, and at most $4(L/s)$ dyadic squares $R_{Q_2} \subset R_{T_2}$ of side $s$ at distance $m s$ from $\partial R_{T_2}$ ($m \ge 0$). Summing $4(L/s)\cdot s^2 (1+m)^{-36}$ over $m \ge 0$ gives $\lesssim L s$, and summing geometrically over dyadic $s \le L$ yields $\lesssim L^2 = |R_{T_2}|$. Hence
\[
\left\| \sum_{Q \in \bP} c_Q \Psi_Q \right\|_{L^2(\R^2)}^2
\lesssim \sum_{Q \in \bP} |c_Q|^2 + \epsilon^2 \sum_{T \in \bT_{2D,\epsilon}} |R_T|
\lesssim \sum_{Q \in \bP} |c_Q|^2.
\]
Pairing $\sum_{Q \in \bP} c_Q \Psi_Q$ with $g_\ell$ and applying Cauchy--Schwarz yields $\sum_{Q \in \bP} |c_Q|^2 \lesssim \|g_\ell\|_{L^2(\R^2)}^2$, which gives~\eqref{eq:2d-bessel}.
\end{proof}

\begin{remark}[1D Lacey--Thiele Energy Lemma]\label{rem:1d-energy}
Dropping the $x_1$-coordinate in Proposition~\ref{prop:2d-energy} (using $3\omega_{p,\mathrm{hi}}$ for 1D 2-trees, where $4(L/s)$ is replaced by $2$ boundary endpoints of $I_q$) recovers the standard 1D Lacey--Thiele energy decomposition~\cite{LaceyThiele2000}: for any $h \in L^2(\R)$ and dyadic $e > 0$, removing strongly disjoint 1D trees $\bT_e[h]$ of total length $\sum_{q \in \bT_e[h]} |I_q| \lesssim e^{-2}\|h\|_{L^2(\R)}^2$ leaves every remaining 1D 2-tree with $\langle h, \varphi_p\rangle$-energy at most $e$.
\end{remark}

%----------------------------------------------------------------------
\subsection{Stopping-Square Fiberwise Energy Decomposition}\label{subsec:fiber-decomp}
%----------------------------------------------------------------------

To pass from the 2D Carleson packing bound~\eqref{eq:2d-carleson} to a fiberwise energy bound without logarithmic losses, we use the following elementary Carleson moment inequality (which will also be used in Section~\ref{sec:rem}).

\begin{lemma}[Carleson Moments]\label{lem:carleson-moments}
Let $R_0$ be a dyadic interval in $\R$ or a dyadic square in $\R^2$, and let $\{W(R)\}_{R \subset R_0}$ be nonnegative weights on its dyadic sub-intervals (or sub-squares), finitely many of them nonzero, with
\[
\sum_{R \subset R_1} W(R)|R| \le |R_1| \qquad \text{for every dyadic } R_1 \subset R_0.
\]
Then $F := \sum_{R \subset R_0} W(R)\1_R$ satisfies $\int_{R_0} F^n \le n!\,|R_0|$ for every integer $n \ge 1$.
\end{lemma}

\begin{proof}
The case $n = 1$ is the hypothesis. For dyadic $R_1 \subset R_0$ set $F_{R_1} := \sum_{R \subset R_1} W(R)\1_R$. At any point $x$, let $R_1 \supsetneq R_2 \supsetneq \cdots$ be the $R \ni x$ with $W(R) \ne 0$ and $s_i := F_{R_i}(x) = \sum_{l \ge i} W(R_l)$. Then $s_i^n - s_{i+1}^n \le n s_i^{n-1} W(R_i)$, and summing over $i$ gives $F^n \le n \sum_R W(R)\1_R F_R^{n-1}$. Integrating and applying the case $n - 1$ on each $R$ yields $\int_{R_0} F^n \le n \sum_R W(R)\,(n-1)!\,|R| \le n!\,|R_0|$.
\end{proof}

We now bridge the global 2D energy decomposition of Proposition~\ref{prop:2d-energy} to a fiberwise 1D energy decomposition for $\widetilde{c}_p(x_1)$ with zero logarithmic loss in $K$.

\begin{proposition}[Zero-Log Fiberwise Energy Decomposition for $\widetilde{c}_p$]\label{prop:fiber-decomp}
For every dyadic $e > 0$, there exists a collection of 1D fiber trees $\{\cT(q) : q \in \bT_e^{(2,\ell)}(x_1)\}$ (locally constant on $x_1$-intervals of length $2^{13}$ and independent of any mass cutoff $\mu$), with union $\bE_e^{*,(2,\ell)}(x_1) := \bigcup_{q \in \bT_e^{(2,\ell)}(x_1)} \cT(q)$, such that:
\begin{enumerate}[label=(\arabic*)]
\item \emph{(Zero-log integrated tree measure):}
\[
\int_{\R} \sum_{q \in \bT_e^{(2,\ell)}(x_1)} |I_q|\, dx_1 \lesssim e^{-2} \|g_\ell\|_{L^2(\R^2)}^2,
\]
with implicit constant independent of $K, e, \ell$.
\item \emph{(Remaining fiber energy):} Every 1D 2-tree $\cT_2(q)$ disjoint from $\bE_e^{*,(2,\ell)}(x_1)$ satisfies
\[
\frac{1}{|I_q|} \sum_{p \in \cT_2(q)} \left| \widetilde{c}_p(x_1) \right|^2 \le e^2.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:x1-expand}, it suffices to prove the single-$n$ statement for a fixed $n \in \Z$ and $a_Q := a_Q^{(n)}$: for every dyadic $\widetilde{e} > 0$, construct $\bE_{\widetilde{e}}^{*,(n)}(x_1) = \bigcup_{q \in \bT_{\widetilde{e}}^{*,(n)}(x_1)} \cT(q)$ of integrated measure $\lesssim \widetilde{e}^{-2}\|g_\ell\|_2^2$ such that every remaining 1D 2-tree $\cT_2(q)$ has $\frac{1}{|I_q|}\sum_{p \in \cT_2(q)} |a_{Q(x_1,p)}^{(n)}|^2 |I_p| \le \widetilde{e}^2$. Indeed, choosing $c_0 > 0$ so that $3 c_0^2 \sum_{n\in\Z}(1+|n|)^{-4} \le 1$, picking dyadic $e_n \in [\frac{1}{2} c_0(1+|n|)^8 e,\, c_0(1+|n|)^8 e]$, and setting $\bT_e^{(2,\ell)}(x_1) := \bigcup_{n\in\Z} \bT_{e_n}^{*,(n)}(x_1)$ gives total measure $\lesssim (\sum_{n\in\Z}(1+|n|)^{-16}) e^{-2}\|g_\ell\|_2^2 \lesssim e^{-2}\|g_\ell\|_2^2$, while on any remaining 1D 2-tree $\cT_2(q)$,~\eqref{eq:ctilde-expand} yields
\[
\frac{1}{|I_q|} \sum_{p \in \cT_2(q)} |\widetilde{c}_p(x_1)|^2
\le 3 \sum_{n \in \Z} (1+|n|)^{-20} e_n^2
\le 3 c_0^2 \left(\sum_{n\in\Z} (1+|n|)^{-4}\right) e^2 \le e^2.
\]

Fix $n \in \Z$ and write $e$ in place of $\widetilde{e}$. Run Proposition~\ref{prop:2d-energy} once globally on $a_Q$ to obtain $\bigsqcup_\epsilon \bE_{2D,\epsilon}$, and set $C := 64$.

\emph{Step 1: High 2D levels $\epsilon \ge e/C$.} Remove all 1D tiles $p$ with $Q(x_1,p) \in \bigcup_{\epsilon \ge e/C} \bE_{2D,\epsilon}$. For each $\epsilon \ge e/C$ and each $T = (I_1(T) \times I_2(T), \xi_T) \in \bT_{2D,\epsilon}$ with $x_1 \in I_1(T)$, the vertical slice $\cT_T(x_1) := \{p : Q(x_1,p) \in \cT(T)\}$ has $I_p \subset I_2(T)$ and $\xi_T \in \Omega_p$, so partitioning $\cT_T(x_1)$ at $3\omega_{p,\mathrm{hi}}$ makes it a valid 1D fiber tree with top $(I_2(T), \xi_T)$. Integrating its top length over $x_1 \in \R$ and applying~\eqref{eq:2d-bessel} yields
\[
\int_{\R} \sum_{\epsilon \ge e/C} \sum_{\substack{T \in \bT_{2D,\epsilon} \\ x_1 \in I_1(T)}} |I_2(T)|\, dx_1
= \sum_{\epsilon \ge e/C} \sum_{T \in \bT_{2D,\epsilon}} |R_T|
\lesssim \sum_{\epsilon \ge e/C} \epsilon^{-2} \|g_\ell\|_{L^2(\R^2)}^2
\lesssim C^2 e^{-2} \|g_\ell\|_{L^2(\R^2)}^2.
\]

\emph{Step 2: Stopping squares on the low 2D levels $\epsilon_j := 2^{-j} e/C$ ($j \ge 1$).} For each $j \ge 1$ and $T \in \bT_{2D,\epsilon_j}$, set
\[
\cU_j(T) := \bigl\{ Q \in \bE_{2D,\epsilon_j} : R_Q \subset R_T,\ \xi_T \in 7\omega_{Q,\mathrm{hi}} \bigr\}, \qquad
F_T := \sum_{Q \in \cU_j(T)} |a_Q|^2 \1_{R_Q}.
\]
By~\eqref{eq:2d-carleson}, the weights $W(R) := \epsilon_j^{-2}\sum_{Q \in \cU_j(T),\, R_Q = R} |a_Q|^2$ satisfy the hypothesis of Lemma~\ref{lem:carleson-moments} on $R_T$, so $\iint_{R_T} F_T^2 \le 2\epsilon_j^4 |R_T|$. Set $\theta_j := \frac{e^2}{8j^2}$ and let $\cS_j(T)$ be the collection of maximal dyadic squares $R \subset R_T$ (in the grid of the $R_Q$) with $\sum_{Q \in \cU_j(T),\, R_Q \supset R} |a_Q|^2 \ge \theta_j$. Because $\cU_j(T)$ is finite, these squares are pairwise disjoint with union $\{F_T \ge \theta_j\}$, so Chebyshev's inequality gives
\[
\sum_{R \in \cS_j(T)} |R| \le \frac{2\epsilon_j^4}{\theta_j^2}\, |R_T| = \frac{128\, j^4}{C^4\, 16^{j}}\, |R_T|.
\]
For every $R = I_1(R) \times I_2(R) \in \cS_j(T)$ and every $x_1 \in I_1(R)$, remove the 1D fiber tree with top $(I_2(R), \xi_T)$, consisting of all remaining tiles $p$ with $I_p \subset I_2(R)$ and $\xi_T \in \Omega_p$. By~\eqref{eq:2d-bessel}, the integrated top length of these stopping-square trees is
\[
\sum_{j \ge 1} \sum_{T \in \bT_{2D,\epsilon_j}} \sum_{R \in \cS_j(T)} |R|
\lesssim \sum_{j \ge 1} \frac{j^4}{C^4\, 16^{j}}\, \epsilon_j^{-2} \|g_\ell\|_{L^2(\R^2)}^2
= \sum_{j \ge 1} \frac{j^4}{C^2\, 4^{j}}\, e^{-2} \|g_\ell\|_{L^2(\R^2)}^2
\lesssim e^{-2} \|g_\ell\|_{L^2(\R^2)}^2.
\]

\emph{Step 3: Remaining fiber energy.} Suppose that after Steps~1 and~2 some 1D 2-tree $\cT_2(q)$ of remaining tiles at $x_1$ satisfied $\sum_{p \in \cT_2(q)} |a_{Q(x_1,p)}|^2 |I_p| > e^2 |I_q|$. Every remaining tile $p$ has $Q(x_1,p) \in \bigsqcup_{j \ge 1} \bE_{2D,\epsilon_j}$, and the left-hand side equals $\int_{I_q} \sum_{p \in \cT_2(q)} |a_{Q(x_1,p)}|^2 \1_{I_p}(x_2)\,dx_2$. Since $\sum_{j \ge 1} \frac{1}{2j^2} < 1$, there exist $j \ge 1$ and $x_2 \in I_q$ such that the set
\[
\cC := \bigl\{ Q(x_1,p) : p \in \cT_2(q),\ x_2 \in I_p,\ Q(x_1,p) \in \bE_{2D,\epsilon_j} \bigr\}
\]
has total weight $\sum_{Q \in \cC} |a_Q|^2 > \frac{e^2}{2j^2} = 4\theta_j$. The squares $R_Q$ ($Q \in \cC$) all contain $x := (x_1,x_2)$ and are therefore nested; each $Q \in \cC$ has $|a_Q| \le \epsilon_j$ and $\xi_q \in 3\omega_{Q,\mathrm{hi}}$, so each scale carries at most $3$ tiles of $\cC$.

Let $Q \in \cC$ have maximal scale and let $T \in \bT_{2D,\epsilon_j}$ be the 2D tree with $Q \in \cT(T)$. Then $R_Q \subset R_T$ and $\xi_T \in \Omega_Q$, so
\[
|\xi_T - \xi_q| \le |\xi_T - c(\omega_{Q,\mathrm{hi}})| + |c(\omega_{Q,\mathrm{hi}}) - \xi_q| < 2^{15}\, 2^{-k'(Q)}.
\]
Consequently, every $Q' \in \cC$ with $k'(Q') \le k'(Q) - 15$ satisfies $R_{Q'} \subset R_Q \subset R_T$ and $|\xi_T - c(\omega_{Q',\mathrm{hi}})| < (2^{15} 2^{-15} + \frac{3}{2}) 2^{-k'(Q')} < \frac{7}{2} 2^{-k'(Q')}$, that is, $Q' \in \cU_j(T)$. The $15$ excluded scales carry weight at most $45\epsilon_j^2 \le 2\theta_j$ (since $C = 64$ and $j^2 2^{-2j} \le \frac{1}{4}$ for all $j \ge 1$), so $\cC \cap \cU_j(T)$ has weight $> 2\theta_j$. Let $Q_*$ be the tile of smallest scale in $\cC \cap \cU_j(T)$. Then $\sum_{Q'' \in \cU_j(T),\, R_{Q''} \supset R_{Q_*}} |a_{Q''}|^2 \ge 2\theta_j > \theta_j$, so $R_{Q_*} \subset R$ for some $R \in \cS_j(T)$. Writing $Q_* = Q(x_1, p_*)$, we get $x_1 \in I_1(R)$, $I_{p_*} \subset I_2(R)$, and $\xi_T \in 7\omega_{p_*,\mathrm{hi}} \subset \Omega_{p_*}$, so $p_*$ was removed in Step~2, a contradiction. Hence every 1D 2-tree of remaining tiles has energy at most $e$, completing the proof.
\end{proof}

Combining Propositions~\ref{prop:parabolic-split} and~\ref{prop:fiber-decomp} across all bands $|\ell| \le L_0$ yields the complete fiberwise energy decomposition for $T^{\mathrm{pr}}$:

\begin{proposition}[Fiberwise Energy Decomposition for $T^{\mathrm{pr}}$]\label{prop:decomp-pr}
For every dyadic $e > 0$ and every $x_1 \in \R$, there exist a collection of 1D fiber trees $\bT_e^{\mathrm{pr}}(x_1)$ (across $|\ell| \le L_0$, independent of any mass cutoff $\mu$) with union $\bE_e^{*,\mathrm{pr}}(x_1) := \bigcup_{q \in \bT_e^{\mathrm{pr}}(x_1)} \cT(q)$, and monotone remaining active tile sets
\[
\bR_e^{\mathrm{pr}}(x_1) := \bA(x_1) \setminus \bigcup_{e' \ge e} \bE_{e'}^{*,\mathrm{pr}}(x_1)
\]
(the union running over dyadic $e' \ge e$), such that:
\begin{enumerate}[label=(\arabic*)]
\item $\bR_{2e}^{\mathrm{pr}}(x_1) \setminus \bR_e^{\mathrm{pr}}(x_1) \subset \bE_e^{*,\mathrm{pr}}(x_1)$;
\item $N_{\mathrm{pr}}(e) := \int_{\R} \sum_{q \in \bT_e^{\mathrm{pr}}(x_1)} |I_q|\, dx_1 \lesssim e^{-2} |F|$;
\item every 1D 2-tree $\cT_2(q) \subset \bR_e^{\mathrm{pr}}(x_1)$ satisfies $e_{\mathrm{pr}}(\cT_2(q); x_1) \lesssim e$.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix a band $|\ell| \le L_0$ and a dyadic $e > 0$, working at unit scale ($\widetilde{f}_\ell$) using the three-term identity~\eqref{eq:pr-3term} of Proposition~\ref{prop:parabolic-split}:
\begin{itemize}
\item \emph{Family 1:} Run the 1D Lacey--Thiele energy decomposition (Remark~\ref{rem:1d-energy}) at each $x_1 \in \R$ for $h_\ell(x_1,\cdot)$, yielding 1D trees $\bT_e^{(1,\ell)}(x_1)$ of integrated top length $\lesssim e^{-2}\|h_\ell\|_2^2 \le e^{-2}\|\widetilde{f}_\ell\|_2^2$ whose complement has $\langle h_\ell, \varphi_p\rangle$-energy $\le e$.
\item \emph{Family 2:} Apply Proposition~\ref{prop:fiber-decomp} to obtain $\bT_e^{(2,\ell)}(x_1)$ of integrated top length $\lesssim e^{-2}\|g_\ell\|_2^2 \le e^{-2}\|\widetilde{f}_\ell\|_2^2$ whose complement has $\widetilde{c}_p$-energy $\le e$.
\item \emph{Family 3:} At each $x_1$, greedily extract pairwise tile-disjoint 1D 2-trees $\bT_e^{(3,\ell)}(x_1)$ with $\sum_{p \in \cT_2(q)} |b_p^{**}(x_1)|^2 > e^2 |I_q|$; by~\eqref{eq:b-star-L2}, $\int_\R \sum_{q \in \bT_e^{(3,\ell)}(x_1)} |I_q|\,dx_1 \le e^{-2}\int_\R \sum_p |b_p^{**}|^2 \lesssim e^{-2}\|\widetilde{f}_\ell\|_2^2$, and every remaining 1D 2-tree has $b_p^{**}$-energy $\le e$.
\end{itemize}
Pulling back each band $\ell$ via $D_\ell^{-1}$ preserves fiber energy $e$ and cancels the factor $2^{\pm 3\ell}$ between $\int |I_q^{(\ell)}|\,dx_1 = 2^{-3\ell}\int |I_q^{(0)}|\,du_1$ and $\|\widetilde{f}_\ell\|_2^2 = 2^{3\ell}\|f_\ell\|_2^2$. Setting $\bT_e^{\mathrm{pr}}(x_1) := \bigcup_{|\ell| \le L_0}\bigcup_{r=1}^3 \bT_e^{(r,\ell)}(x_1)$ and summing over $|\ell| \le L_0$ via~\eqref{eq:lp-fl} ($\sum_\ell \|f_\ell\|_2^2 \le |F|$) proves (1)--(3).
\end{proof}

%======================================================================
\section{High-Energy Tail for the Truncated Remainder \texorpdfstring{$T^{\mathrm{rem}}$}{T\^{}rem}}\label{sec:rem}
%======================================================================

While active 2-trees of $T^{\mathrm{pr}}$ obey the hard cutoff $e_{\mathrm{pr}} \lesssim \lambda$ (Proposition~\ref{prop:slice-tree}(2)), the truncated remainder $T^{\mathrm{rem}}$ does not. Instead, we show that its fiberwise greedy energy decomposition satisfies a high-energy tail decaying faster than any power of $\lambda/e$ above $\lambda$. We first record the standard $L^2$ bound for the 2D Marcinkiewicz function.

\begin{lemma}[2D Marcinkiewicz Function]\label{lem:marcinkiewicz}
Let $\cR$ be a collection of pairwise disjoint squares in $\R^2$ with centers $c_R$. Then
\[
\cM_*(x) := \sum_{R \in \cR} \frac{\side(R)^3}{\bigl(|x - c_R| + \side(R)\bigr)^3} \qquad \text{satisfies} \qquad \|\cM_*\|_{L^2(\R^2)}^2 \lesssim \sum_{R \in \cR} |R|.
\]
\end{lemma}

\begin{proof}
Let $h \ge 0$ with $\|h\|_{L^2(\R^2)} = 1$. Splitting $\R^2$ into dyadic annuli $|x - c_R| \sim 2^j \side(R)$ ($j \ge 0$) around each $R \in \cR$ gives
\[
\iint_{\R^2} \frac{\side(R)^3}{(|x - c_R| + \side(R))^3}\, h(x)\, dx
\lesssim \sum_{j=0}^\infty 2^{-3j}\cdot 2^{2j} |R| \inf_{z \in R} M_{\mathrm{iso}} h(z)
\lesssim |R| \inf_{z \in R} M_{\mathrm{iso}} h(z).
\]
Summing over the pairwise disjoint $R \in \cR$ and applying Cauchy--Schwarz yields $\iint \cM_* h \lesssim (\sum_{R \in \cR} |R|)^{1/2} \|M_{\mathrm{iso}} h\|_{L^2} \lesssim (\sum_{R \in \cR} |R|)^{1/2}$.
\end{proof}

\begin{proposition}[Exceptional Set and High-Energy Tail for $T^{\mathrm{rem}}$]\label{prop:rem}
Let $p_0 \in (1,\infty) \setminus \{2\}$, $F, G \subset \R^2$ of finite positive measure, $|f| \le \1_F$, and $\lambda := C_0(|F|/|G|)^{1/p_0}$ with $C_0 = C_0(p_0)$ sufficiently large. Let $H$, $\Omega_{p_0} = \{M_S H > \lambda/25\}$, and $\Omega_{p_0}^* = \{M^{(2)}\1_{\Omega_{p_0}} > \frac{1}{10}\}$ be as in~\eqref{eq:exceptional-def}. Then $\Omega_{p_0}$ is open, $|\Omega_{p_0}| \le \frac{1}{320}|G|$, $|\Omega_{p_0}^*| \le \frac{1}{16}|G|$, and
\[
\Omega_{p_0} \supset \left\{ M^{(2)}\!\left(\left(\sum_{\ell \in \Z} \bigl(C^{(1)} f_\ell + |f_\ell|\bigr)^2\right)^{1/2}\right) > \lambda \right\}.
\]

Moreover, the greedy 1D Lacey--Thiele fiberwise energy decomposition of $e_{\mathrm{rem}}$ on $\bA(x_1)$ (partitioning $\bA(x_1) = \bigsqcup_e \bE_e^{\mathrm{rem}}(x_1)$, $\bE_e^{\mathrm{rem}}(x_1) = \bigcup_{q \in \bT_e^{\mathrm{rem}}(x_1)} \cT(q)$ from highest dyadic $e > 0$ downward, with monotone remaining sets $\bR_e^{\mathrm{rem}}(x_1) := \bA(x_1) \setminus \bigcup_{e' \ge e} \bE_{e'}^{\mathrm{rem}}(x_1)$ on which every 1D 2-tree has $e_{\mathrm{rem}} \le e$) satisfies, for every integer $m \ge 2$ and every dyadic $e > 0$,
\begin{equation}\label{eq:Nrem-bound}
N_{\mathrm{rem}}(e) := \int_{\R} \sum_{q \in \bT_e^{\mathrm{rem}}(x_1)} |I_q|\, dx_1 \lesssim_m e^{-2} |F| \min\Bigl(1, \Bigl(\frac{\lambda}{e}\Bigr)^{2(m-1)}\Bigr),
\end{equation}
with implicit constant independent of $L_0, K, M, F, G, p_0$.
\end{proposition}

\begin{proof}
\emph{Step 1: Properties of $\Omega_{p_0}$.} By Fefferman--Stein's vector-valued inequality for $M_S$, Rubio de Francia's vector-valued bound for $C^{(1)}$ (via Hunt--Young~\cite{HuntYoung1974}), and~\eqref{eq:lp-fl} (all valid for $1 < p_0 < \infty$), we have $\|H\|_{L^{p_0}}^{p_0} \lesssim_{p_0} \|f\|_{L^{p_0}}^{p_0} \le |F|$, so $|\Omega_{p_0}| \lesssim_{p_0} \lambda^{-p_0}|F| = C_0^{-p_0}|G| \le \frac{1}{320}|G|$ for $C_0 = C_0(p_0)$ large enough. By the weak-type $(1,1)$ bound for $M^{(2)}$, $|\Omega_{p_0}^*| \le 20|\Omega_{p_0}| \le \frac{1}{16}|G|$. Since $(\sum_{\ell \in \Z} (C^{(1)} f_\ell + |f_\ell|)^2)^{1/2} \le H$ a.e.\ and $M^{(2)} \le M_S$, the stated inclusion holds. For each band $\ell$, let $M_{\mathrm{par},\ell} := D_\ell M_{\mathrm{iso}} D_\ell^{-1}$ and
\[
\Omega^{(\ell)} := \{M_{\mathrm{par},\ell}(C^{(1)} f_\ell) > \lambda\} \cup \{M_{\mathrm{par},\ell} f_\ell > \lambda\}.
\]
Since $M_{\mathrm{par},\ell} \le M_S$, we have $H > \lambda$ on $\Omega^{(\ell)}$, hence $M_S H > \lambda/25$ on $5R$ for every $\ell$-parabolic dyadic square $R \subset \Omega^{(\ell)}$. Writing $5\Omega^{(\ell)}$ for the union of the $5R$ over the maximal $\ell$-parabolic dyadic squares $R \subset \Omega^{(\ell)}$, we obtain $\Omega_{p_0} \supset \bigcup_\ell 5\Omega^{(\ell)}$.

\emph{Step 2: Single-band $2m$-th moment expansion and sub-tile frequency freezing ($m \ge 2$).} Fix a band $\ell$ and rescale by $D_\ell$ to unit scale ($\widetilde{f}_\ell$, active tiles $\bA^{(\ell)}$, $\Omega := \delta_\ell(\Omega^{(\ell)})$ with maximal dyadic squares $\cR$, and selected trees $\bT_e^{\mathrm{rem},(\ell)}(x_1)$). We bound the $P^{(1),\tau_q}_{\ge 2^{k'}}$ part of $c_p^{\mathrm{rem}}$; the smooth freezing terms $c_p^{(n)}$ ($n \in \Z$, decaying as $(1+|n|)^{-10}$) have no jump at $\xi_1 = \tau_q$ and satisfy the identical (in fact simpler) estimates, summable over $n \in \Z$ by running the greedy selection separately for the main part and for each $n$ at threshold $\sim e(1+|n|)^{-3}$ and taking the union of selected trees.

For each $q \in \bT_e^{\mathrm{rem},(\ell)}(x_1)$, the greedy selection guarantees $\frac{e^2}{4}|I_q| \le \sum_{p \in \cT_2(q)} |c_p^{\mathrm{rem}}(\tau_q; x_1)|^2$ (splitting into the $3$ sub-classes $\sigma \in \{-1,0,1\}$ where $\xi_q \in \omega_{p,\mathrm{hi}} + \sigma|\omega_{p,\mathrm{hi}}|$ and fixing one $\sigma$ carrying at least $\frac{1}{3}$ of the energy). Set $S_q^{\mathrm{rem}}(x_1,x_2)^2 := \sum_{p \in \cT_2(q)} |I_p|^{-1}\1_{I_p}(x_2) |c_p^{\mathrm{rem}}(\tau_q; x_1)|^2$. Expanding the $m$-th power and choosing a largest spatial interval $I_{p_1} \supset I_{p_2},\dots,I_{p_m}$ (at most $m$ choices) gives
\begin{multline}\label{eq:rem-2m-expand}
\int_{I_q} S_q^{\mathrm{rem}}(x_1,x_2)^{2m}\, dx_2 \\
\le m \sum_{p_1 \in \cT_2(q)} |c_{p_1}^{\mathrm{rem}}(\tau_q; x_1)|^2 \fint_{I_{p_1}} \biggl( \sum_{\substack{p' \in \cT_2(q) \\ I_{p'} \subset I_{p_1}}} \frac{\1_{I_{p'}}(x_2)}{|I_{p'}|} |c_{p'}^{\mathrm{rem}}(\tau_q; x_1)|^2 \biggr)^{m-1} dx_2.
\end{multline}

Fix $p_1 \in \cT_2(q)$ of scale $|I_{p_1}| = 2^{k_1}$ with center frequency $\tau_{p_1} = \sqrt{c(\omega_{p_1,\mathrm{hi}})}$. Every sub-tile $p' \in \cT_2(q)$ (in the same $\sigma$-class) with $I_{p'} \subset I_{p_1}$ has scale $2^{k'} \le 2^{k_1}$, and both shifted dyadic intervals $\omega_{p_1,\mathrm{hi}} + \sigma 2^{-k_1}$ and $\omega_{p',\mathrm{hi}} + \sigma 2^{-k'}$ contain $\xi_q$, so $\omega_{p_1,\mathrm{hi}} + \sigma 2^{-k_1} \subset \omega_{p',\mathrm{hi}} + \sigma 2^{-k'}$. Thus $\omega_{p'}$ is uniquely determined by $(p_1, \sigma, k')$, completely independent of $q$ and $x_1$. Let $\cT_2^{\mathrm{act}}(p_1,\sigma; x_1)$ denote the collection of all active tiles $p'$ (with $I_{p'} \subset I_{p_1}$) having this uniquely determined frequency pair $\omega_{p'}$, and write $c_{p'}^{\mathrm{rem}}(\tau_{p_1}; x_1) := \langle P^{(1),\tau_{p_1}}_{\ge 2^{k'}} \widetilde{f}_\ell(x_1,\cdot), \varphi_{p'}\rangle_{x_2}$. Since $|\tau_q - \tau_{p_1}| \le \frac{3}{4} 2^{-k_1} \le \frac{3}{4} 2^{-k'}$, we write
\begin{align*}
\widehat{P^{(1),\tau_q}_{\ge 2^{k'}}}(\xi_1) - \widehat{P^{(1),\tau_{p_1}}_{\ge 2^{k'}}}(\xi_1)
&= \underbrace{\bigl(\1_{(-\infty,\tau_q)}(\xi_1) - \1_{(-\infty,\tau_{p_1})}(\xi_1)\bigr)\widehat{\Phi}\bigl(2^{k'}(\xi_1 - \tau_{p_1})\bigr)}_{\text{(A)}} \\
&\qquad + \underbrace{\1_{(-\infty,\tau_q)}(\xi_1)\Bigl(\widehat{\Phi}\bigl(2^{k'}(\xi_1 - \tau_q)\bigr) - \widehat{\Phi}\bigl(2^{k'}(\xi_1 - \tau_{p_1})\bigr)\Bigr)}_{\text{(B)}}
\end{align*}
and freeze $\tau_q \to \tau_{p_1}$ inside $I_{p_1}$:
\begin{itemize}
\item \emph{Term (A):} Since $\widehat{\Phi} \equiv 1$ on $[-4,4]$ and $2^{k'}|\xi_1 - \tau_{p_1}| \le \frac{3}{4}$ everywhere between $\tau_{p_1}$ and $\tau_q$, Term (A) equals $\widehat{P^{(1),\tau_q}}(\xi_1) - \widehat{P^{(1),\tau_{p_1}}}(\xi_1)$ identically, independent of $k'$. Since $|(P^{(1),\tau_q} - P^{(1),\tau_{p_1}})\widetilde{f}_\ell| \le C^{(1)} \widetilde{f}_\ell + |\widetilde{f}_\ell|$ and all $p'$ are active, Proposition~\ref{prop:slice-tree}(2) gives 1D BMO energy $\lesssim \lambda$ on $I_{p_1}$, so Lemma~\ref{lem:carleson-moments} bounds the $(m-1)$-th moment of its square function on $I_{p_1}$ by $\lesssim_m \lambda^{2(m-1)}|I_{p_1}|$, pointwise in $x_1$.
\item \emph{Term (B):} Setting $\delta := 2^{k'}(\tau_q - \tau_{p_1})$ ($|\delta| \le \frac{3}{4} 2^{k'-k_1}$), the inverse Fourier transform of $\widehat{\Phi}(\cdot - \delta) - \widehat{\Phi}(\cdot)$ is $(e^{2\pi i\delta u} - 1)\Phi(u)$, which has Schwartz decay of order $20$ and amplitude $\lesssim 2^{k'-k_1}$. Convolving against $|P^{(1),\tau_q}\widetilde{f}_\ell| \le C^{(1)}\widetilde{f}_\ell + |\widetilde{f}_\ell|$ and integrating against $|I_{p'}|^{-1/2}\overline{\varphi_{p'}}$ gives
\[
|I_{p'}|^{-1/2} |\text{(B)}_{p'}(x_1)| \lesssim 2^{k'-k_1} \inf_{z \in Q_{p'}(x_1)} \bigl(M_{\mathrm{iso}}(C^{(1)}\widetilde{f}_\ell)(z) + M_{\mathrm{iso}}\widetilde{f}_\ell(z)\bigr) \lesssim 2^{k'-k_1}\lambda,
\]
since $p'$ active implies $Q_{p'}(x_1) := [x_1 - |I_{p'}|/2, x_1 + |I_{p'}|/2] \times I_{p'}$ meets $\R^2 \setminus \Omega$. Summing squares over $k' \le k_1$ gives $\lesssim \lambda^2$ pointwise.
\end{itemize}
Consequently, the inner integral in~\eqref{eq:rem-2m-expand} is bounded by $C_m\lambda^{2(m-1)} + C_m E_{p_1,m}^{\tau_{p_1}}(x_1)$, where
\[
E_{p_1,m}^{\tau_{p_1}}(x_1) := \frac{1}{|I_{p_1}|} \int_{I_{p_1}} \left( \sum_{\substack{p' \in \cT_2^{\mathrm{act}}(p_1,\sigma; x_1) \\ I_{p'} \subset I_{p_1}}} \frac{\1_{I_{p'}}(x_2)}{|I_{p'}|} \left| c_{p'}^{\mathrm{rem}}(\tau_{p_1}; x_1) \right|^2 \right)^{m-1} dx_2
\]
depends only on $(p_1, \sigma, x_1)$ and not on $q$.

\emph{Step 3: Bernstein majorization of $p_1$.} Because each tile $p_1$ belongs to at most one tree $q \in \bT_e^{\mathrm{rem},(\ell)}(x_1)$ at each $x_1$, summing~\eqref{eq:rem-2m-expand} over $q$, integrating over $x_1 \in \R$, and partitioning $\R = \bigsqcup_{|I_1|=2^{k_1}} I_1$ yields
\begin{multline}\label{eq:rem-outer}
\int_\R \sum_{q \in \bT_e^{\mathrm{rem},(\ell)}(x_1)} \int_{I_q} S_q^{\mathrm{rem}}(x_1,x_2)^{2m}\, dx_2\,dx_1
\lesssim_m \lambda^{2(m-1)} \sum_{p_1} \int_\R |c_{p_1}^{\mathrm{rem}}|^2\,dx_1 \\
+ \sum_{p_1} \sum_{|I_1|=2^{k_1}} \int_{\substack{x_1 \in I_1 \\ p_1 \in \bA^{(\ell)}(x_1)}} |c_{p_1}^{\mathrm{rem}}(x_1)|^2 E_{p_1,m}^{\tau_{p_1}}(x_1)\,dx_1.
\end{multline}
By Lemma~\ref{lem:freeze}(3), $c_{p_1}^{\mathrm{rem}}(x_1)$ depends only on $P_{Q_{\omega_{p_1}}^*} \widetilde{f}_\ell$ and has $\xi_1$-Fourier support in $[\tau_{p_1} - 16\cdot 2^{-k_1}, \tau_{p_1} + 16\cdot 2^{-k_1}]$. Setting $a_{p_1}(y_1) := \langle (P_{Q_{\omega_{p_1}}^*} \widetilde{f}_\ell)(y_1,\cdot), \varphi_{p_1}\rangle_{x_2}$ and choosing $\widetilde{\Phi} \in \mathcal{S}(\R)$ with $\widehat{\widetilde{\Phi}} \equiv 1$ on $[-16,16]$, we have $c_{p_1}^{\mathrm{rem}} = \widetilde{\Phi}_{2^{k_1}}^{\tau_{p_1}} *_{x_1} c_{p_1}^{\mathrm{rem}}$ and $|c_{p_1}^{\mathrm{rem}}| \lesssim |\widetilde{\Phi}_{2^{k_1}}| *_{x_1} (C^{(1)} a_{p_1} + M^{(1)} a_{p_1})$ uniformly in $\tau_q$. By Cauchy--Schwarz,
\[
\sup_{x_1 \in I_1,\, \tau_q \in \sqrt{3\omega_{p_1,\mathrm{hi}}}} |c_{p_1}^{\mathrm{rem}}(x_1)|^2
\lesssim \sum_{n \in \Z} (1+|n|)^{-10} \fint_{I_1 + n|I_1|} \bigl(|C^{(1)} a_{p_1}|^2 + |M^{(1)} a_{p_1}|^2\bigr)\, dy_1 =: A(I_1, p_1)^2.
\]
Using $L^2(\R)$ boundedness of $C^{(1)}, M^{(1)}$, the 1D Gabor frame bound in $x_2$, and $O(1)$ overlap of $\{Q_{\omega_{p_1}}^*\}$ gives
\begin{equation}\label{eq:rem-L2-outer}
\sum_{p_1} \sum_{|I_1|=|I_{p_1}|} |I_1| A(I_1, p_1)^2 \lesssim \sum_{\omega_{p_1}} \|P_{Q_{\omega_{p_1}}^*} \widetilde{f}_\ell\|_{L^2(\R^2)}^2 \lesssim \|\widetilde{f}_\ell\|_{L^2(\R^2)}^2.
\end{equation}
In particular, $\sum_{p_1} \int_\R |c_{p_1}^{\mathrm{rem}}|^2\,dx_1 \lesssim \|\widetilde{f}_\ell\|_2^2$, which already gives the $e^{-2}\|\widetilde{f}_\ell\|_2^2$ bound in~\eqref{eq:Nrem-bound} for all $e > 0$ (via $e^2 \sum_q |I_q| \lesssim \sum_{p_1} |c_{p_1}^{\mathrm{rem}}|^2$).

\emph{Step 4: Fixed-$\tau_{p_1}$ 2D Carleson packing on $Q = I_1 \times I_{p_1}$.} Pulling $A(I_1, p_1)^2$ outside the $x_1 \in I_1$ integral in~\eqref{eq:rem-outer}, it remains to show
\[
\cJ_m(Q) := \fint_{I_1} E_{p_1,m}^{\tau_{p_1}}(x_1)\, dx_1 \lesssim_m \lambda^{2(m-1)}.
\]
Because $\tau_{p_1}$ is fixed, we may modulate it out before decomposing: set
\[
u(y_1,y_2) := e^{-2\pi i(\tau_{p_1} y_1 + \tau_{p_1}^2 y_2)} P^{(1),\tau_{p_1}} \widetilde{f}_\ell(y_1,y_2),
\qquad
\psi_{p'}(y_2) := e^{-2\pi i\tau_{p_1}^2 y_2}\varphi_{p'}(y_2),
\]
so that $|u| \le \frac{1}{2}(C^{(1)} \widetilde{f}_\ell + |\widetilde{f}_\ell|)$ and
\[
c_{p'}^{\mathrm{rem}}(\tau_{p_1}; x_1) = \bigl\langle (\Phi_{2^{k'}} *_{x_1} u)(x_1,\cdot), \psi_{p'}\bigr\rangle_{x_2}.
\]
Note that $\supp\widehat{\psi_{p'}} \subset [-(c+4)\cdot 2^{-k'}, -(c-4)\cdot 2^{-k'}]$, so $\int \psi_{p'} = 0$ and the annuli are pairwise disjoint across scales $k'$. For a function $v$ on $\R^2$ and a dyadic square $R' = I_1' \times I_{p'} \subset Q$ of side $2^{k'}$ (with $p'$ the sub-tile of $p_1$ over $I_{p'}$ determined above), set
\[
W_v(R') := \sup\Bigl\{ |I_{p'}|^{-1} \bigl|\langle (\Phi_{2^{k'}} *_{x_1} v)(x_1,\cdot), \psi_{p'}\rangle_{x_2}\bigr|^2 : x_1 \in I_1',\ p' \in \bA^{(\ell)}(x_1) \Bigr\}
\]
(zero if there is no such $x_1$). The integrand of $E_{p_1,m}^{\tau_{p_1}}$ is at most $(\sum_{R' \subset Q} W_u(R')\1_{R'})^{m-1}$ on $Q$, so by Lemma~\ref{lem:carleson-moments} it suffices to prove the 2D Carleson packing bound
\begin{equation}\label{eq:rem-packing}
\sum_{R' \subset R} W_u(R')\,|R'| \lesssim \lambda^2 |R| \qquad \text{for every dyadic square } R \subset Q.
\end{equation}
Form the 2D isotropic Calder\'on--Zygmund decomposition $u = g + b$ on the maximal dyadic squares $R_j \in \cR$ of $\Omega$ (of side $s_j$):
\[
g := u\1_{\R^2\setminus\Omega} + \sum_{j} \left(\fint_{R_j} u\right)\1_{R_j}, \qquad
b := \sum_{j} \left(u - \fint_{R_j} u\right)\1_{R_j} =: \sum_{j} b_j,
\]
with $\|g\|_{L^\infty(\R^2)} \le 4\lambda$, $\iint b_j = 0$, and $\|b_j\|_{L^1} \le 8\lambda|R_j|$, so $W_u \le 2W_g + 2W_b$. Fix a dyadic square $R \subset Q$ of side $L$. If $W_u(R') \ne 0$, then $R'$ contains a point outside $\delta_\ell(\Omega_{p_0}) \supset 5\Omega$, so $R' \not\subset 5R_j$ for every $j$.
\begin{itemize}
\item \emph{Good part $g$:} By Cauchy--Schwarz, with $w_{I}(y_1) := (1 + \dist(y_1, I)/|I|)^{-10}$,
\[
W_v(R')\,|R'| \lesssim \int_\R w_{I_1'}(y_1)\, \bigl|\langle v(y_1,\cdot), \psi_{p'}\rangle_{x_2}\bigr|^2\, dy_1.
\]
For $g_0 := g\1_{3R}$, summing over $I_1'$ (where $\sum_{I_1'} w_{I_1'} \lesssim 1$) and then over $p'$, using Plancherel in $y_2$ across the disjoint annuli and Schwartz decay within each scale, gives $\sum_{R' \subset R} W_{g_0}(R')|R'| \lesssim \|g_0\|_{L^2(\R^2)}^2 \lesssim \lambda^2|R|$. The function $g - g_0$ is bounded by $4\lambda$ and supported at distance $\ge L$ from $R$, so Schwartz decay of $\Phi_{2^{k'}}\overline{\psi_{p'}}$ gives $W_{g-g_0}(R') \lesssim (2^{k'}/L)^{20}\lambda^2$, which sums to $\lesssim \lambda^2|R|$ over $R' \subset R$.
\item \emph{Bad part $b$:} Let $R' \subset R$ have side $2^{k'}$ with $W_u(R') \ne 0$, and let $x_1 \in I_1'$. If $s_j \le 2^{k'}$, then $\iint b_j = 0$ and the scale-$2^{k'}$ gradient bound on $\Phi_{2^{k'}}\overline{\psi_{p'}}$ give
\[
|I_{p'}|^{-1/2} \left| \langle (\Phi_{2^{k'}} *_{x_1} b_j)(x_1,\cdot), \psi_{p'} \rangle \right|
\lesssim \lambda \frac{s_j^3}{2^{3k'}} \left(1 + \frac{\dist(R_j, R')}{2^{k'}}\right)^{-10};
\]
if $s_j > 2^{k'}$, then $R' \not\subset 5R_j$ forces $\dist(R_j, R') \ge s_j$, and Schwartz decay gives
\[
|I_{p'}|^{-1/2} \left| \langle (\Phi_{2^{k'}} *_{x_1} b_j)(x_1,\cdot), \psi_{p'} \rangle \right|
\lesssim \lambda \frac{s_j^2}{2^{2k'}} \left(\frac{2^{k'}}{\dist(R_j, R') + s_j}\right)^{10}.
\]
Summing these bounds over the squares $R' \ni x$ shows that the $R_j \subset 5R$ contribute at most $C\lambda^2 \cM_*^R(x)^2$ to $\sum_{R' \ni x} W_b(R')$, where $\cM_*^R$ is the Marcinkiewicz function of $\{R_j \in \cR : R_j \subset 5R\}$, and $\int_R (\cM_*^R)^2 \lesssim |R|$ by Lemma~\ref{lem:marcinkiewicz}. Every other $R_j$ has $\dist(R_j, R') + s_j \ge L$ (either $s_j > L \ge 2^{k'}$, or $s_j \le L$ and $R_j$ is disjoint from $3R$). Since the $R_j$ are pairwise disjoint, those with $\dist(R_j, R') + s_j \sim D$ have total area $\lesssim D^2$, so both displayed bounds sum over them to at most $C\lambda \sum_{D \gtrsim L} D^2\, 2^{8k'} D^{-10} \lesssim \lambda (2^{k'}/L)^8$, whose square again sums to $\lesssim \lambda^2|R|$ over $R' \subset R$.
\end{itemize}
This proves~\eqref{eq:rem-packing}, and hence $\cJ_m(Q) \lesssim_m \lambda^{2(m-1)}$.

\emph{Step 5: Summing over bands $\ell$.} Substituting $\cJ_m(Q) \lesssim_m \lambda^{2(m-1)}$ and~\eqref{eq:rem-L2-outer} into~\eqref{eq:rem-outer} and applying Jensen's inequality on $I_q$ yields, for every integer $m \ge 2$,
\[
e^{2m} \int_\R \sum_{q \in \bT_e^{\mathrm{rem},(\ell)}(u_1)} |I_q^{(0)}|\, du_1
\lesssim_m \lambda^{2(m-1)} \|\widetilde{f}_\ell\|_{L^2(\R^2)}^2.
\]
Rescaling back to original coordinates multiplies the left-hand side by $2^{-3\ell}$ while $\|\widetilde{f}_\ell\|_2^2 = 2^{3\ell}\|f_\ell\|_2^2$, cancelling $2^{\pm 3\ell}$ identically. Summing over $|\ell| \le L_0$ via~\eqref{eq:lp-fl} ($\sum_\ell \|f_\ell\|_2^2 \le |F|$) gives $N_{\mathrm{rem}}(e) \lesssim_m e^{-2}(\lambda/e)^{2(m-1)}|F|$, which together with the $L^2$ bound from Step~3 proves~\eqref{eq:Nrem-bound}.
\end{proof}

%======================================================================
\section{Combining the Decompositions and Proof of Theorem~\ref{thm:main}}\label{sec:completion}
%======================================================================

We now glue the fiberwise energy decompositions for $T^{\mathrm{pr}}$ (Proposition~\ref{prop:decomp-pr}) and $T^{\mathrm{rem}}$ (Proposition~\ref{prop:rem}) into a single monotone filtration, combine it with the independent fiberwise mass partition (Proposition~\ref{prop:mass}), and complete the proof of Theorem~\ref{thm:main}.

\begin{proposition}[Glued Energy Filtration]\label{prop:glued-filtration}
Let $e_\lambda$ be the unique dyadic number in $[\lambda, 2\lambda)$. With $\bR_e^{\mathrm{pr}}(x_1)$, $\bT_e^{\mathrm{pr}}(x_1)$ from Proposition~\ref{prop:decomp-pr} and $\bR_e^{\mathrm{rem}}(x_1)$, $\bT_e^{\mathrm{rem}}(x_1)$ from Proposition~\ref{prop:rem}, define the monotone filtration
\begin{equation}\label{eq:Se-def}
\bS_e(x_1) := \begin{cases}
\bR_e^{\mathrm{pr}}(x_1) \cap \bR_e^{\mathrm{rem}}(x_1) & (e \le e_\lambda), \\
\bR_e^{\mathrm{rem}}(x_1) & (e > e_\lambda),
\end{cases}
\qquad
\bP_e(x_1) := \bS_{2e}(x_1) \setminus \bS_e(x_1).
\end{equation}
Then $\bA(x_1) = \bigsqcup_{e} \bP_e(x_1)$ (up to zero-energy tiles), and for every dyadic $e > 0$:
\begin{enumerate}[label=(\arabic*)]
\item every 1D 2-tree $\cT_2(q) \subset \bP_e(x_1)$ (in particular, every singleton tile in $\bP_e(x_1)$) satisfies $e_{\mathrm{tot}}(\cT_2(q); x_1) \lesssim e$;
\item there is a collection of 1D fiber trees $\bT_e(x_1)$ covering $\bP_e(x_1)$ whose integrated top length $N(e) := \int_\R \sum_{q \in \bT_e(x_1)} |I_q|\,dx_1$ satisfies
\begin{equation}\label{eq:Ne-combined}
N(e) \lesssim e^{-2}|F| \quad (e \le e_\lambda),
\qquad
N(e) \lesssim_m e^{-2}|F|\Bigl(\frac{\lambda}{e}\Bigr)^{2(m-1)} \quad (e > e_\lambda,\ \forall m \ge 2).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Because $\bR_e^{\mathrm{pr}}$ and $\bR_e^{\mathrm{rem}}$ are nondecreasing in $e$ and $\bR_e^{\mathrm{pr}} \cap \bR_e^{\mathrm{rem}} \subset \bR_e^{\mathrm{rem}}$, the family $\bS_e(x_1)$ is nondecreasing in $e$, and $\bA(x_1) = \bigsqcup_e \bP_e(x_1)$ up to tiles of zero total energy.

For (1), take any 1D 2-tree $\cT_2(q) \subset \bP_e(x_1) \subset \bS_{2e}(x_1)$. If $e < e_\lambda$, then $2e \le e_\lambda$, so $\cT_2(q) \subset \bR_{2e}^{\mathrm{pr}}(x_1) \cap \bR_{2e}^{\mathrm{rem}}(x_1)$, giving $e_{\mathrm{pr}} \lesssim e$ and $e_{\mathrm{rem}} \le 2e$. If $e \ge e_\lambda$, then $\cT_2(q) \subset \bR_{2e}^{\mathrm{rem}}(x_1)$ gives $e_{\mathrm{rem}} \le 2e$, while Proposition~\ref{prop:slice-tree}(2) (the hard $O(\lambda)$ cutoff on active tiles) gives $e_{\mathrm{pr}} \lesssim \lambda \lesssim e$. In both cases $e_{\mathrm{tot}} = e_{\mathrm{pr}} + e_{\mathrm{rem}} \lesssim e$.

For (2), define $\bT_e(x_1)$ by:
\begin{itemize}
\item $\bT_e^{\mathrm{pr}}(x_1) \cup \bT_e^{\mathrm{rem}}(x_1)$ when $e < e_\lambda$, covering $(\bR_{2e}^{\mathrm{pr}} \setminus \bR_e^{\mathrm{pr}}) \cup (\bR_{2e}^{\mathrm{rem}} \setminus \bR_e^{\mathrm{rem}}) \supset \bP_e$, with $N(e) \le N_{\mathrm{pr}}(e) + N_{\mathrm{rem}}(e) \lesssim e^{-2}|F|$;
\item $(\bigcup_{e' \ge e_\lambda} \bT_{e'}^{\mathrm{pr}}(x_1)) \cup \bT_{e_\lambda}^{\mathrm{rem}}(x_1)$ when $e = e_\lambda$, covering $(\bA \setminus \bR_{e_\lambda}^{\mathrm{pr}}) \cup (\bR_{2e_\lambda}^{\mathrm{rem}} \setminus \bR_{e_\lambda}^{\mathrm{rem}}) \supset \bP_{e_\lambda}$, with $N(e_\lambda) \le \sum_{e' \ge e_\lambda} N_{\mathrm{pr}}(e') + N_{\mathrm{rem}}(e_\lambda) \lesssim e_\lambda^{-2}|F|$;
\item $\bT_e^{\mathrm{rem}}(x_1)$ when $e > e_\lambda$, covering $\bR_{2e}^{\mathrm{rem}} \setminus \bR_e^{\mathrm{rem}} = \bP_e$, with $N(e) = N_{\mathrm{rem}}(e) \lesssim_m e^{-2}|F|(\lambda/e)^{2(m-1)}$ for every integer $m \ge 2$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Section~\ref{subsec:reduction-summary} (Propositions~\ref{prop:band-reduction} and~\ref{prop:diag},~\eqref{eq:L2-par}, Marcinkiewicz interpolation, and Fatou's lemma), it suffices to establish~\eqref{eq:rwt-goal} for the active part of the discretized model operator $T$ in~\eqref{eq:model-T-intro} on $G' = G \setminus \Omega_{p_0}^*$ (which is independent of $L_0, K, M$ and satisfies $|G \setminus G'| \le \frac{1}{16}|G|$ by Proposition~\ref{prop:rem}), for every $p \in (1,\infty) \setminus \{2\}$ and measurable $F, G \subset \R^2$ in the regime~\eqref{eq:FG-regime}, uniformly in $L_0, K, M$.

For every dyadic $e > 0$ and dyadic $\mu \in (0,1]$, intersect the independent fiberwise mass partition $\bM_\mu(x_1)$ from Proposition~\ref{prop:mass} with the glued energy layer $\bP_e(x_1)$ from Proposition~\ref{prop:glued-filtration}:
\[
\bP_{e,\mu}(x_1) := \bM_\mu(x_1) \cap \bP_e(x_1).
\]
At each fixed $x_1 \in \R$, the collection $\bP_{e,\mu}(x_1)$ is covered both by $\{\cT(Q) \cap \bP_{e,\mu}(x_1) : Q \in \bT_\mu(x_1)\}$ and by $\{\cT(q) \cap \bP_{e,\mu}(x_1) : q \in \bT_e(x_1)\}$. Choose whichever cover has smaller total top-interval length at $x_1$, enumerate its trees as $\cT^{(1)}, \cT^{(2)}, \dots$, and replace each by the pairwise disjoint subset $\widetilde{\cT}^{(i)} := \cT^{(i)} \setminus \bigcup_{r < i} \cT^{(r)}$. This partitions $\bP_{e,\mu}(x_1)$ into tree subsets $\widetilde{\cT}^{(i)}$ satisfying the hypotheses of Proposition~\ref{prop:slice-tree}(1) (with mass $\le \mu$ and energy $\lesssim e$). Applying~\eqref{eq:lt-tree} to each $\widetilde{\cT}^{(i)}$, integrating over $x_1 \in \R$ via $\int \min(A,B) \le \min(\int A, \int B)$, and applying~\eqref{eq:mass-count} yields
\[
\left| \langle T f, g\1_{G'} \rangle \right|
\lesssim \sum_{e > 0} \sum_{0 < \mu \le 1} e\,\mu\, \min\!\left(\frac{|G'|}{\mu},\, N(e)\right).
\]

Set $\alpha := \frac{1/p - 1/p_0}{1 - 2/p_0}$. Both when $1 < p_0 < p < 2$ (where $\frac{1}{2} < \frac{1}{p} < \frac{1}{p_0} < 1$, so both numerator and denominator are negative and $\frac{1}{p_0} - \frac{1}{p} < \frac{1}{2}(\frac{2}{p_0} - 1)$) and when $2 < p < p_0 < \infty$ (where $0 < \frac{1}{p_0} < \frac{1}{p} < \frac{1}{2}$, so both numerator and denominator are positive and $\frac{1}{p} - \frac{1}{p_0} < \frac{1}{2}(1 - \frac{2}{p_0})$), we have $0 < \alpha < \frac{1}{2}$ and hence $1 - 2\alpha > 0$. Fix an integer $m \ge 2$ with $2m\alpha > 1$. Bounding $\min(|G'|/\mu, N(e)) \le (|G|/\mu)^{1-\alpha} N(e)^\alpha$, summing $\mu^\alpha$ geometrically over dyadic $\mu \in (0,1]$, and substituting~\eqref{eq:Ne-combined} gives
\begin{align*}
\left| \langle T f, g\1_{G'} \rangle \right|
&\lesssim_\alpha \sum_{e > 0} e\, |G|^{1-\alpha} N(e)^\alpha \\
&\lesssim_{\alpha,m} |F|^\alpha |G|^{1-\alpha} \left( \sum_{0 < e \le e_\lambda} e^{1-2\alpha} + \sum_{e > e_\lambda} e^{1-2\alpha} \Bigl(\frac{\lambda}{e}\Bigr)^{2(m-1)\alpha} \right) \\
&\lesssim_{\alpha,m} \lambda^{1-2\alpha} |F|^\alpha |G|^{1-\alpha}
= C_0^{1-2\alpha} |F|^{\alpha + \frac{1-2\alpha}{p_0}} |G|^{1 - \alpha - \frac{1-2\alpha}{p_0}}
\lesssim_p |F|^{1/p} |G|^{1-1/p},
\end{align*}
since $\alpha + \frac{1-2\alpha}{p_0} = \frac{1}{p_0} + \alpha(1 - \frac{2}{p_0}) = \frac{1}{p}$. This proves~\eqref{eq:rwt-goal} and completes the proof of Theorem~\ref{thm:main}.
\end{proof}

%======================================================================
\section{Proofs of the Initial Reductions and Discretization}\label{sec:reductions}
%======================================================================

In this final section we supply the proofs of Propositions~\ref{prop:band-reduction} and~\ref{prop:diag}, together with the discretization of the off-diagonal cones and the estimate for inactive tiles.

%----------------------------------------------------------------------
\subsection{Proof of Proposition~\ref{prop:band-reduction} and Coarse Scales}\label{subsec:proof-band}
%----------------------------------------------------------------------

\begin{proof}[Proof of Proposition~\ref{prop:band-reduction}]
Since the rectangles $(2^\ell, 2^{\ell+1}] \times (2^{2\ell}, 2^{2\ell+2}]$ ($\ell \in \Z$) are pairwise disjoint, Plancherel's theorem immediately gives $\sum_{\ell \in \Z} \|f_\ell\|_{L^2(\R^2)}^2 \le \|f\|_{L^2(\R^2)}^2$. To prove the $L^p$ square-function bound in~\eqref{eq:lp-fl}, pick smooth bump functions $\chi^{(1)} \in C_c^\infty((\frac{1}{2}, 4))$ equal to $1$ on $[1,2]$ and $\chi^{(2)} \in C_c^\infty((\frac{1}{2}, 8))$ equal to $1$ on $[1,4]$, and let $\widetilde{P}_\ell$ be the smooth Fourier multiplier $\chi^{(1)}(2^{-\ell}\xi_1)\chi^{(2)}(2^{-2\ell}\xi_2)$. Then $f_\ell = P_{(2^\ell, 2^{\ell+1}]}^{(1)} P_{(2^{2\ell}, 2^{2\ell+2}]}^{(2)} (\widetilde{P}_\ell f)$. By the vector-valued boundedness of 1D interval Fourier projections on $L^p(\R^2; \ell^2)$ (M.~Riesz's theorem and Marcinkiewicz--Zygmund) and 2D Littlewood--Paley theory,
\[
\left\| \left(\sum_{\ell \in \Z} |f_\ell|^2\right)^{1/2} \right\|_{L^p(\R^2)}
\lesssim_p \left\| \left(\sum_{\ell \in \Z} |\widetilde{P}_\ell f|^2\right)^{1/2} \right\|_{L^p(\R^2)}
\lesssim_p \|f\|_{L^p(\R^2)}.
\]

For~\eqref{eq:band-dom}, let $t > 0$ and choose the unique $\ell \in \Z$ with $t \in [2^\ell, 2^{\ell+1})$. Partitioning $(0,t]\times(0,t^2]$ into four disjoint rectangles gives
\[
P_{(0,t]\times(0,t^2]} f
= P_{(0,2^\ell]\times(0,2^{2\ell}]} f
+ P_{(2^\ell, t]\times(0,2^{2\ell}]} f
+ P_{(0,2^\ell]\times(2^{2\ell}, t^2]} f
+ P_{(-\infty,t]\times(-\infty,t^2]} f_\ell,
\]
so~\eqref{eq:band-dom} holds with $A f := A_0 f + A_1 f + A_2 f$, where
\begin{align*}
A_0 f &:= \sup_{\ell \in \Z} \bigl| P_{(0,2^\ell]\times(0,2^{2\ell}]} f \bigr|, \\
A_1 f &:= \sup_{\ell \in \Z}\; \sup_{t \in [2^\ell, 2^{\ell+1}]} \bigl| P_{(2^\ell, t]\times(0,2^{2\ell}]} f \bigr|,
\qquad
A_2 f := \sup_{\ell \in \Z}\; \sup_{t \in [2^\ell, 2^{\ell+1}]} \bigl| P_{(0,2^\ell]\times(2^{2\ell}, t^2]} f \bigr|.
\end{align*}
We verify that $A_0, A_1, A_2$ are bounded on $L^p(\R^2)$ for every $1 < p < \infty$:
\begin{itemize}
\item \emph{Lacunary parabolic maximal operator $A_0$:} Set $f_+ := P_{(0,\infty)^2} f$ (bounded on $L^p(\R^2)$ by M.~Riesz). Choose $\chi \in C_c^\infty((-1,1))$ with $\chi \equiv 1$ on $[-\frac{1}{2}, \frac{1}{2}]$, and write $\1_{(0,1]}(u) = \chi(u) + r(u)$ on $(0,\infty)$, where $r(u) := (1-\chi(u))\1_{(0,1]}(u)$ is supported in $[\frac{1}{2}, 1]$. Let $R_\ell^{(1)}, R_\ell^{(2)}$ be the 1D Fourier multipliers $r(2^{-\ell}\xi_1)$ and $r(2^{-2\ell}\xi_2)$. Expanding $(\chi(2^{-\ell}\xi_1) + r(2^{-\ell}\xi_1))(\chi(2^{-2\ell}\xi_2) + r(2^{-2\ell}\xi_2))$ on $\supp\widehat{f_+}$ splits $A_0 f$ into four terms:
  \begin{enumerate}[label=(\roman*)]
  \item the $\chi \cdot \chi$ term is dominated pointwise by $C M_S f_+$;
  \item the $\chi \cdot r$ term is dominated pointwise by
  \[
  C M^{(1)}\Bigl(\sup_{\ell \in \Z} |R_\ell^{(2)} f_+|\Bigr)
  \le C M^{(1)}\!\left(\left(\sum_{\ell \in \Z} |R_\ell^{(2)} f_+|^2\right)^{1/2}\right);
  \]
  writing $r(2^{-2\ell}\xi_2) = (1-\chi(2^{-2\ell}\xi_2))\1_{(0,2^{2\ell}]}(\xi_2)\,\widetilde{\chi}(2^{-2\ell}\xi_2)$ for a smooth $\widetilde{\chi} \in C_c^\infty((\frac{1}{4}, 2))$ equal to $1$ on $[\frac{1}{2}, 1]$, vector-valued M.~Riesz and 1D Littlewood--Paley in $x_2$ bound this in $L^p(\R^2)$ by $\lesssim_p \|f_+\|_{L^p}$;
  \item the $r \cdot \chi$ term is symmetric;
  \item the $r \cdot r$ term is bounded by $(\sum_\ell |R_\ell^{(1)} R_\ell^{(2)} f_+|^2)^{1/2}$, which is bounded on $L^p(\R^2)$ by vector-valued M.~Riesz in both coordinates and 2D Littlewood--Paley.
  \end{enumerate}
\item \emph{Strip maximal operators $A_1, A_2$:} Writing $P_{(2^\ell, t]\times(0,2^{2\ell}]} f = P_{(-\infty,t]}^{(1)}(P_{(0,2^{2\ell}]}^{(2)} P_{(2^\ell, 2^{\ell+1}]}^{(1)} f)$ and using $\sup_t |P_{(-\infty,t]}^{(1)} h| \lesssim C^{(1)} h + |h|$, we have
\[
A_1 f \lesssim \left( \sum_{\ell \in \Z} \Bigl( C^{(1)}\bigl(P_{(0,2^{2\ell}]}^{(2)} P_{(2^\ell, 2^{\ell+1}]}^{(1)} f\bigr) + \bigl| P_{(0,2^{2\ell}]}^{(2)} P_{(2^\ell, 2^{\ell+1}]}^{(1)} f \bigr| \Bigr)^2 \right)^{1/2}.
\]
By Rubio de Francia's vector-valued Carleson bound for $C^{(1)}$ on $L^p(\ell^2)$ (via Hunt--Young~\cite{HuntYoung1974}), vector-valued M.~Riesz in $x_2$, and 1D Littlewood--Paley in $x_1$ for the sharp dyadic projections $P_{(2^\ell, 2^{\ell+1}]}^{(1)} f$, we obtain $\|A_1 f\|_{L^p(\R^2)} \lesssim_p \|f\|_{L^p(\R^2)}$. The operator $A_2$ is bounded symmetrically by exchanging the coordinates. \qedhere
\end{itemize}
\end{proof}

\begin{remark}[Coarse Scales $8 \le k' \le 12$ in $T_1^{(\ell)}$]\label{rem:coarse-scales}
In the off-diagonal cone $T_1^{(\ell)}$, each individual scale $k' = k + 8 \in \{8,9,10,11,12\}$ has $x_2$-multiplier $\widehat{\psi}(2^{k'-8-2\ell}(\xi_2 - t^2))$ (a modulated $L^1$-normalized Schwartz bump at scale $2^{k'-8-2\ell}$) applied to $P^{(1),t}_{< 2^{k'-\ell}} f_\ell$, which is bounded pointwise by $C(C^{(1)} f_\ell + M^{(1)} C^{(1)} f_\ell + |f_\ell| + M^{(1)} f_\ell)$. Taking $\sup_\ell$ and dominating by the $\ell^2$ sum over $\ell$, Fefferman--Stein, vector-valued Carleson--Hunt, and~\eqref{eq:lp-fl} bound these five scales on $L^p(\R^2)$ for every $1 < p < \infty$. Thus we may restrict to $k' \ge 13$.
\end{remark}

%----------------------------------------------------------------------
\subsection{Proof of Proposition~\ref{prop:diag} (Multi-Scale Parabolic Diagonal)}\label{subsec:proof-diag}
%----------------------------------------------------------------------

\begin{proof}[Proof of Proposition~\ref{prop:diag}]
With the parabolic dilation $D_\ell h(x_1,x_2) = h(2^\ell x_1, 2^{2\ell} x_2)$, we have $T_{\mathrm{dia}}^{(\ell)} = D_\ell T_{\mathrm{dia},0} D_\ell^{-1}$, where
\[
T_{\mathrm{dia},0} h(x) := \sup_{t \in [1,2]} \Bigl|\iint_{\R^2} h(x-y) e^{2\pi i(t y_1 + t^2 y_2)} K_{\mathrm{dia}}(y)\,dy\Bigr|, \qquad
K_{\mathrm{dia}}(y) := \sum_{\substack{j,k \ge 0 \\ |j-k| \le 7}} \psi_j(y_1)\psi_k(y_2).
\]
Because $|j - k| \le 7$ and $\psi \in \mathcal{S}(\R)$ has $\int \psi = 0$ and $\supp \widehat{\psi} \subset (-8,-2)$, $K_{\mathrm{dia}}$ is a smooth 2D isotropic Calder\'on--Zygmund kernel ($|K_{\mathrm{dia}}(y)| \lesssim |y|^{-2}$, $|\nabla K_{\mathrm{dia}}(y)| \lesssim |y|^{-3}$, $\widehat{K_{\mathrm{dia}}} \in L^\infty(\R^2)$). By Zorin-Kranich~\cite{ZorinKranich2021} (extending Sj\"olin~\cite{Sjolin1971} to non-homogeneous H\"older kernels) and Grafakos--Martell--Soria~\cite[Theorem~1.1]{GMS2005}, the maximally modulated operator
\[
h \mapsto \sup_{\xi \in \R^2} \Bigl|\iint_{\R^2} h(x-y) e^{2\pi i\xi\cdot y} K_{\mathrm{dia}}(y)\,dy\Bigr|
\]
---and hence $T_{\mathrm{dia},0}$---is bounded on $L^p(\R^2)$ for every $1 < p < \infty$, and on $L^2(w)$ for every isotropic $A_2(\R^2)$ weight $w$ with norm controlled by $[w]_{A_2(\R^2)}$.

For $2 \le p < \infty$, conjugation by $D_\ell$ preserves the $L^p(\R^2) \to L^p(\R^2)$ operator norm, so $\|T_{\mathrm{dia}}^{(\ell)}\|_{L^p\to L^p} = \|T_{\mathrm{dia},0}\|_{L^p\to L^p} \lesssim_p 1$ uniformly in $\ell \in \Z$. Applying $\ell^2 \hookrightarrow \ell^p$ and~\eqref{eq:lp-fl} gives
\begin{align*}
\left\| \sup_{\ell \in \Z} \left| T_{\mathrm{dia}}^{(\ell)} f_\ell \right| \right\|_{L^p(\R^2)}^p
&\le \sum_{\ell \in \Z} \left\| T_{\mathrm{dia}}^{(\ell)} f_\ell \right\|_{L^p(\R^2)}^p
\lesssim_p \sum_{\ell \in \Z} \|f_\ell\|_{L^p(\R^2)}^p \\
&\le \left\| \left(\sum_{\ell \in \Z} |f_\ell|^2\right)^{1/2} \right\|_{L^p(\R^2)}^p
\lesssim_p \|f\|_{L^p(\R^2)}^p.
\end{align*}

For $1 < p < 2$, every strong (rectangular) Muckenhoupt weight $w \in A_2^*(\R\times\R)$ satisfies $w \in A_2(\R^2)$ with $[w]_{A_2(\R^2)} \le [w]_{A_2^*}$, and $A_2^*(\R\times\R)$ is invariant under every two-parameter dilation $D_\ell$. Hence $\|T_{\mathrm{dia}}^{(\ell)}\|_{L^2(w)\to L^2(w)} \le \Phi([w]_{A_2^*})$ uniformly in $\ell \in \Z$. Set $h := (\sum_{\ell \in \Z} |f_\ell|^2)^{1/2} \in L^p(\R^2)$ with $\|h\|_{L^p} = 1$, and run the strong Rubio de Francia algorithm
\[
u := \cR_{S,p}(h) := \sum_{n=0}^\infty \bigl(2\|M_S\|_{L^p\to L^p}\bigr)^{-n} M_S^n(h) \in A_1^*(\R\times\R),
\]
so $u \ge h$, $\|u\|_{L^p} \le 2$, and $[u]_{A_1^*} \le 2\|M_S\|_{L^p\to L^p}$. Set $w := u^{p-2}$. Since $0 < 2-p < 1$, Jensen's inequality gives $w^{-1} = u^{2-p} \in A_1^* \subset A_2^*$, hence $w \in A_2^*$ with $[w]_{A_2^*} \le (2\|M_S\|_{L^p\to L^p})^{2-p}$. Applying H\"older's inequality with exponents $(\frac{2}{p}, \frac{2}{2-p})$ and~\eqref{eq:lp-fl} yields
\begin{align*}
\left\| \sup_{\ell \in \Z} \left| T_{\mathrm{dia}}^{(\ell)} f_\ell \right| \right\|_{L^p(\R^2)}^p
&\le \left( \iint_{\R^2} \sum_{\ell \in \Z} \left| T_{\mathrm{dia}}^{(\ell)} f_\ell \right|^2 w \right)^{p/2} \left( \iint_{\R^2} w^{-\frac{p}{2-p}} \right)^{1 - p/2} \\
&\lesssim_p \left( \iint_{\R^2} h^2 u^{p-2} \right)^{p/2} \|u\|_{L^p}^{p(1 - p/2)}
\le \|u\|_{L^p}^p \lesssim_p \|f\|_{L^p(\R^2)}^p. \qedhere
\end{align*}
\end{proof}

%----------------------------------------------------------------------
\subsection{Discretization of the Off-Diagonal Cones and Inactive Tiles}\label{subsec:discretize}
%----------------------------------------------------------------------

\paragraph{Discretization of $T_1^{(\ell)}$ into the model~\eqref{eq:model-T-intro}.}
At unit scale ($\ell = 0$), the scale-$2^{k'}$ multiplier $\widehat{\psi}(2^{k'-8}(\xi_2 - t^2))$ is supported in $\{512\cdot 2^{-k'} \le t^2 - \xi_2 \le 2048\cdot 2^{-k'}\}$ and depends on $t^2$ rather than only on the dyadic interval $\omega_{p,\mathrm{hi}} \ni t^2$ of length $2^{-k'}$. As in Lemma~\ref{lem:freeze}(2), write $t^2 = c(\omega_{p,\mathrm{hi}}) + 2^{-k'}\delta'$ with $\delta' \in [-\frac{1}{2}, \frac{1}{2}]$. Expanding $\delta' \mapsto \widehat{\psi}(2^{k'-8}(\xi_2 - c(\omega_{p,\mathrm{hi}}) - 2^{-k'}\delta'))$ into a Fourier series on $[-1,1]$ (after multiplying by a smooth cutoff in $\delta'$) expresses the $x_2$-multiplier as $\sum_{n' \in \Z} e^{\pi i n'\delta'}$ times $t$-independent multipliers supported in $\{511\cdot 2^{-k'} \le c(\omega_{p,\mathrm{hi}}) - \xi_2 \le 2049\cdot 2^{-k'}\}$ with $C^M$-norms $\lesssim_M (1+|n'|)^{-10}$. Partitioning each $t$-independent multiplier into $O(1)$ smooth pieces of frequency width $2^{-k'}$ at fixed separation $c \in [512, 2048)$ over $O(1)$ shifted dyadic grids (taking $c \in \frac{1}{3}\Z$ when the lower frequency interval lies in a $\frac{1}{3}$-shifted grid, as in the Lean formalization, which leaves all nestedness and separation estimates unchanged) and expanding each piece in a standard 1D wave-packet frame expresses $T_1^{(\ell)}$ as a rapidly converging sum over $n' \in \Z$ of model operators of the form~\eqref{eq:model-T-intro} with packets $\varphi_p^{(n')}$ and an extra unimodular factor $e^{\pi i n'\delta'(x)}$. On a 2-tree with top frequency $\xi_q$, this factor is an $x$-independent unimodular constant times $1 + O(|n'| 2^{k'}|t(x)^2 - \xi_q|)$, whose $O(\cdot)$ error sums geometrically over scales just like the freezing error in Lemma~\ref{lem:freeze}; elsewhere only $|e^{\pi i n'\delta'}| = 1$ is used. Since $\Omega_{p_0}$ does not depend on $n'$, it suffices to fix $n'$, $c$, and one shifted grid and prove~\eqref{eq:rwt-goal} for~\eqref{eq:model-T-intro}.

\paragraph{Symmetry of the second off-diagonal cone $T_2^{(\ell)}$.}
In $T_2^{(\ell)}$, the inner sum over $0 \le k \le j + 7$ telescopes to $\eta(2^{j+8-2\ell}(\xi_2 - t^2)) = \cF(P^{(2), t^2}_{< 2^{j+8-2\ell}})(\xi_2)$, while $\widehat{\psi}(2^{j-\ell}(\xi_1 - t))$ is supported in $\{2\cdot 2^{\ell-j} \le t - \xi_1 \le 8\cdot 2^{\ell-j}\}$. Re-indexing by $k' := j + 10$ (handling the finitely many coarse scales as in Remark~\ref{rem:coarse-scales}) gives separation $t - \xi_1 \in [2^{11}\cdot 2^{\ell-k'}, 2^{13}\cdot 2^{\ell-k'}]$ and $\xi_2$-truncation scale $2^{k'-2-2\ell}$ (whose flat zone has width $16\cdot 2^{2\ell-k'}$, comfortably containing $|t^2 - \tau_q^2| \le 8\cdot 2^{2\ell-k'}$ whenever $|t - \tau_q| \le 2\cdot 2^{\ell-k'}$). Exchanging the roles of $(x_1,\xi_1)$ and $(x_2,\xi_2)$ (with $\xi_2 = \xi_1^2$ in place of $\xi_1 = \sqrt{\xi_2}$, both smooth with derivative $\sim 1$ on $[1,2]\times[1,4]$), the entire proof of Sections~\ref{sec:tiles}--\ref{sec:completion} applies verbatim to $T_2^{(\ell)}$.

\paragraph{Direct estimate for inactive tiles.}
We verify that the inactive tiles ($I_p \subset \Omega_{p_0, x_1}$) satisfy~\eqref{eq:rwt-goal} directly. Since $P^{(1),t}_{< 2^k} = P^{(1),t} - \Phi_{2^k}^t *_{x_1} P^{(1),t}$, the function $U_\ell := \sup_{t,k} |P^{(1),t}_{< 2^k} f_\ell|$ satisfies $U_\ell \lesssim C^{(1)} f_\ell + |f_\ell| + M^{(1)}(C^{(1)} f_\ell + |f_\ell|)$, hence $M^{(2)} U_\ell \lesssim M_S H \le \lambda$ at every point outside $\Omega_{p_0}$ (for a.e.\ $x_1$). Fix $x_1$, a connected component $J$ of the open set $\Omega_{p_0, x_1}$ with endpoint $z \notin \Omega_{p_0, x_1}$, and an inactive tile $p$ with $I_p \subset J$ and $|I_p| = \rho |J|$ ($\rho \le 1$). By the decay of $\varphi_p$, uniformly in $t(x)$,
\begin{align*}
|I_p|^{-1/2} \bigl| \langle P^{(1),t(x)}_{<2^{k'(p)-\ell}} f_\ell(x_1,\cdot), \varphi_p \rangle_{x_2} \bigr|
&\lesssim \sum_{n \in \Z} (1+|n|)^{-38} \fint_{I_p + n|I_p|} U_\ell(x_1,y_2)\, dy_2 \\
&\lesssim \rho^{-1} M^{(2)} U_\ell(x_1,z) \lesssim \rho^{-1}\lambda.
\end{align*}
If $x_2 \in G'_{x_1}$ then $x_2 \notin 3J$ (by definition of $\Omega_{p_0}^*$), and at each scale only one $\omega_{p,\mathrm{hi}}$ (in band $\ell(x)$) has $x \in E_2(p)$. Summing $|\widetilde{\varphi}_p(x_2)| \lesssim |I_p|^{-1/2}(1 + \dist(x_2,I_p)/|I_p|)^{-40}$ over the $I_p \subset J$ of one scale and then over the dyadic ratios $\rho \le 1$ bounds the inactive tiles below $J$ at $x$ by $\lesssim \lambda \sum_\rho \rho^{38} (\dist(x_2,J)/|J|)^{-39} \lesssim \lambda (\dist(x_2,J)/|J|)^{-39}$. Integrating over $x_2 \notin 3J$, summing over the components $J$ of $\Omega_{p_0,x_1}$, and integrating in $x_1$ shows that all inactive tiles together contribute at most
\[
C\lambda |\Omega_{p_0}| \lesssim \lambda |G| = C_0 |F|^{1/p_0} |G|^{1-1/p_0} \lesssim_p |F|^{1/p} |G|^{1-1/p}
\]
to $|\langle Tf, g\1_{G'}\rangle|$, where the last step uses~\eqref{eq:FG-regime} ($|F| \le |G|$ with $p_0 < p$ when $1 < p < 2$, and $|F| \ge |G|$ with $p_0 > p$ when $2 < p < \infty$).

%======================================================================

\end{document}